\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalBigg}{221A}
\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.05in,vmargin=1.04in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{14,69,89}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Cancellation in the first Betti number of age-dependent random graphs and stable limits for Poisson overlaps},
pdfauthor={Mark Gladden - Astra 6.3}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\hPi}{\widehat\Pi}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\IQR}{\operatorname{IQR}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Law}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cK}{\mathcal K}
\newcommand{\cO}{\mathcal O}
\newcommand{\op}{o_{\PP}}
\newcommand{\Op}{O_{\PP}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\scal}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\perp\!\!\!\perp}
\allowdisplaybreaks[2]
\title{\vspace{-1.5em}\bfseries\color{ink}Cancellation in the first Betti number of\\age-dependent random graphs and\\stable limits for Poisson overlaps}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the age-dependent random connection model, the interquartile width of the first Betti number can change order as the connection threshold varies. We work on the induced unit-intensity Poisson interval of length $n$ with fixed $\beta>0$ and $1/2<\gamma<1$. The response to an old vertex is positive for small $\beta$ and negative for large $\beta$. Away from its zeros the width has order $n^\gamma$ and the stable index is $1/\gamma$. At every zero no deterministic centering and scaling give a nondegenerate law of that index. Centered at $n$ times the Betti density, the fluctuations there are Gaussian on scale $\sqrt n$ for $\gamma<2/3$ and $\sqrt{n\log n}$ at equality. For $\gamma>2/3$ the limit is spectrally negative stable of index $2/\gamma-1$, and the median exceeds the mean by more than the fluctuation scale. We derive the signed single and pair responses from homology maps. At finitely many distinct thresholds the second limit has full dimension and is independent of the common stable driver. No fixed finite linear combination of clique counts removes this second fluctuation at a given threshold. Three separately induced windows at two thresholds reveal its scale without ages. For nonlinear observations of fixed-intensity Poisson grains with bounded homothetic shape and a power-law size density, the same ordered overlap calculation gives stable and Gaussian limits at every Charlier rank.
\end{abstract}

\section{What changes at cancellation}\label{sec:main}

At a cancellation threshold the interquartile width grows more slowly than the $n^\gamma$ scale suggested by the oldest vertices. When $\gamma>2/3$, the probability of observing more loops than the mean then tends to one. The explanation involves two different effects of an old vertex. It can close paths into loops, and it can fill loops with triangles. When these effects balance in the spatial average, the first stable term disappears. Pairs of old vertices can still affect many of the same loops. A single exceptionally old vertex can still fill the entire window, with consequences for the expectation and the variance.

Let $\Pi$ be Poisson with intensity $dx\dd u$ on $\R\times(0,1]$. Restrict to $W=[0,n]$. A smaller mark means an older vertex. For $u\le v$ join $(x,u)$ and $(y,v)$ precisely when
\begin{equation}\label{rule}
 |x-y|\le \lambda u^{-\gamma}v^{\gamma-1},\qquad
 \lambda=\beta/2,\qquad \beta>0,\quad 1/2<\gamma<1 .
\end{equation}
Both parameters are fixed as $n\to\infty$. The ground intensity is one and the sample size is Poisson. Use ordinary distance and the induced graph on all points of the interval, without thinning. Let $X_W$ be the flag complex, with one simplex for every clique of the undirected graph. Write $B_n=B_W=\dim H_1(X_W)$, with coefficients in $\mathbb F_2$ or any one fixed field. All constants referring to homology use this field. Set
\[
 \alpha=1/\gamma,\qquad p=\alpha-1,\qquad \nu=1+2p,\qquad
 R=u^{-\gamma},\qquad du\ \longmapsto\ \alpha R^{-1-\alpha}\dd R
 \quad(R\ge1).
\]
In point integrals $W$ includes the entire mark space unless specified. Write $\hPi=\Pi-dx\dd u$ and
\begin{align}
 S_n&=\int_W R\dd\hPi=\sum_{(x,u)\in\Pi|_W}u^{-\gamma}-\frac n{1-\gamma},\nonumber\\
 \log\E e^{i t Z_\alpha}
 &=\int_0^\infty (e^{it r}-1-it r)\alpha r^{-1-\alpha}\dd r .
 \label{driver}
\end{align}
We use positive jumps for $Z_\alpha$ and compensate over the whole ray. In particular $c>0$ will mean a right power tail. All convergence statements are as $n\to\infty$ unless another limit is specified. The interquartile width is the difference between the upper and lower quartiles defined using left quantiles.

\begin{theorem}[First Betti number]\label{th:main}
There is a density $b=\lim_{n\to\infty}\E B_n/n>0$ and a continuous signed coefficient $c=c(\beta,\gamma)$ given by \eqref{profile} below. For every fixed $\gamma$ in \eqref{rule}, $c$ is strictly positive for all sufficiently small $\beta>0$ and strictly negative for all sufficiently large $\beta$. Its zero set in $\beta$ is nonempty and compact in $(0,\infty)$. We have
\begin{equation}\label{leading}
 n^{-\gamma}(B_n-\E B_n)\ \Rightarrow\ c Z_\alpha .
\end{equation}
One may replace $\E B_n$ by $nb$. Define $s_n$ for the whole parameter range by the table below. At every zero of $c$,
\[
 \frac{B_n-nb}{s_n}\Rightarrow Y,\qquad
 \begin{array}{ccl}
 \toprule
 \gamma & s_n & \text{law of }Y\\
 \midrule
 (1/2,2/3)&\sqrt n & \text{centered Gaussian}\\
 2/3&\sqrt{n\log n} & \text{centered Gaussian}\\
 (2/3,1)& n^{1/\nu} & \text{centered spectrally negative }\nu\text{-stable}\\
 \bottomrule
 \end{array}
\]
All three laws are nondegenerate. No deterministic centering and positive scaling at a zero can give a nondegenerate $\alpha$-stable law.

For all the parameters in \eqref{rule}, the constant $d$ in \eqref{profile} satisfies
\begin{equation}\label{mean}
 \E B_n=nb-d n^{1-p}+O\big(n^{(1-p)/(2-\gamma)}\big),
 \qquad n^{(1-p)/(2-\gamma)}=o(s_n).
\end{equation}
At a zero, $d>0$. In the first two rows the exact expectation is also a valid centering. In the last row at a zero,
\begin{equation}\label{drift}
 (B_n-\E B_n)/n^{1-p}\ \longrightarrow_{\PP}\ d ,
\end{equation}
and no positive deterministic scaling with this expectation centering gives a nondegenerate limit. At every parameter $\Var B_n\sim V n^{3-\alpha}$ with $V>0$ given in \eqref{rawvar}. The centered statistic divided by its standard deviation tends to zero in probability.
\end{theorem}

We give the constants next. All homology is ordinary, including $H_0$, with $H_j(\varnothing)=0$ for $j\ge0$. For a subcomplex $L\subset X$ define
\begin{equation}\label{D}
 D(X,L)=\dim\ker(H_0 L\to H_0 X)-\rk(H_1 L\to H_1 X).
\end{equation}
For $0\le a\le1$ let $Y_a$ be the subcomplex induced by marks at most $a$. Put
\begin{align}
 h(a)&=\lim_{n\to\infty}n^{-1}\E D(X_W,Y_a),&
 A(t)&=1\wedge(\lambda/|t|)^{1/(1-\gamma)},\quad A(0)=1,\nonumber\\
 f(t)&=h(A(t)),&
 c&=\int_\R f(t)\dd t,\qquad
 d=\frac{\alpha}{p(1-p)}\int_\R |t|^p f(t)\dd t .
 \label{profile}
\end{align}
Here $A(t)$ is the age cap for \emph{younger} neighbors at distance $R|t|$ from an inserted vertex. Section~\ref{sec:cond} treats older neighbors separately. The plateau $f(t)=-b$ on $[-\lambda,\lambda]$ describes complete coning. Changing variables outside the plateau gives the equivalent formula
\[
 c=\beta\left[-b+(1-\gamma)\int_0^1 a^{\gamma-2} h(a)\dd a\right].
\]

For $z=(x,u)$ let $a_z(y)=A((y-x)/R)$. Define the finite-interval weights
\begin{equation}\label{clipped}
 G_W(z)=\int_W h(a_z(y))\dd y,\qquad
 K_W(z,z')=-\int_W h\big(\min(a_z(y),a_{z'}(y))\big)\dd y .
\end{equation}
For any functional $B$, write $\Delta_z B=B(\Pi+\delta_z)-B(\Pi)$, using the indicated window for all insertions. If $z'=(x',v)$ is older, write $r=v^{-\gamma}=Rw$, $x'=x+Rz_0$. The full-line pair weight is $R J(w,z_0)$, where
\begin{align}
 J(w,z_0)&=-\int_\R f\big(\max(|t|,|t-z_0|/w)\big)\dd t,\nonumber\\
 dM(w,z_0)&=\alpha^2 w^{-1-\alpha}\dd w\dd z_0,\qquad w>1,\quad z_0\in\R .
 \label{pair}
\end{align}
Use the continuous extension at $w=1$. The weights are deterministic approximations. In particular $G_W$ need not equal the exact first Poisson projection kernel.

\begin{theorem}[Two scales on the same sample]\label{th:joint}
Fix distinct $0<\beta_1<\dots<\beta_m$ and the same $\gamma$ and Poisson input at each threshold. Use bold letters for the vectors of quantities defined above. Then
\begin{equation}\label{joint}
 \left(\frac{S_n}{n^\gamma},
 \frac{\mathbf B_n-n\mathbf b-\mathbf c S_n}{s_n}\right)
 \Rightarrow (Z_\alpha,\mathbf Y),\qquad Z_\alpha\ind\mathbf Y .
\end{equation}
The second law has a smooth density in $\R^m$ and every nonzero linear combination of its coordinates is nondegenerate. We call such a combination a contrast, without requiring that the weights sum to zero. Below $2/3$ it is Gaussian with covariance \eqref{integrable}. At $2/3$ it is Gaussian with covariance $\tfrac12\int\mathbf J\mathbf J^{\mathsf T}\dd M$. Above $2/3$ its log characteristic function is
\begin{equation}\label{stable}
 \Psi(\xi)=\int dM\int_0^\infty
 \left(e^{i t\scal{\xi}{\mathbf J}}-1-i t\scal{\xi}{\mathbf J}\right)t^{-1-\nu}\dd t .
\end{equation}
For a scalar coordinate with $c\ge0$ the jumps here are only negative. With $c<0$ there are positive jumps, and negative jumps occur exactly when $h$ takes a positive value. Also
\begin{equation}\label{L1}
 \E\norm{\mathbf B_n-\E\mathbf B_n-\mathbf c S_n}
 \le C(n^{1-p}+s_n).
\end{equation}
\end{theorem}

Equivalently, in the second coordinate of \eqref{joint} use
\begin{equation}\label{excent}
 \frac{\mathbf B_n-\E\mathbf B_n-\mathbf c S_n-\mathbf d n^{1-p}}{s_n}.
\end{equation}
The last subtraction is dispensable through $\gamma=2/3$. Above it, even after the leading term is removed, a nonzero drift exceeds the random scale. A nonzero contrast orthogonal to $\mathbf c$ exposes the second law after deterministic centering. A single zero coordinate of $\mathbf c$ needs no contrast.

The proof separates the two scales. Section~\ref{sec:sign} computes the homological changes. Section~\ref{sec:cond} estimates an insertion conditional on all earlier marks. Its first estimate suffices for the leading law and the effect of the interval ends in Section~\ref{sec:mean}. The sharper estimate leaves a compensated sum over ordered pairs. Sections~\ref{sec:tuple} and \ref{sec:finish} derive the second law, including the loss of half the logarithmic variance at the transition. Section~\ref{sec:observe} shows how to see the change in spread, and how far counts of faces can explain it. In Section~\ref{sec:grain} the order of the relevant overlap is the Charlier rank of a coverage statistic.

\subsection{Relation to the questions in the literature}

Hirsch and Juh\'asz \cite[Theorems 2--4, Sections 2.2, 7.4 and 8.4]{HJ} use the induced interval for Betti numbers and anchor their edge statistic by the older endpoint. They prove a variance-normalized Betti CLT for $\gamma<1/4$ and a heavy-tail stable limit for edges. Their discussion of simulations predicts stable first Betti fluctuations of index $1/\gamma$ for $\gamma>1/2$. The skew parameter $-1$ is held fixed for a fit. This discussion supplies neither a general normalization nor a proof of a universal sign. Their poster \cite{Poster} displays a power-normalized conjecture across degrees and illustrates left skew at $\gamma=3/4$ in a presentation using a torus. All our conclusions concern \eqref{rule} on the induced interval. They leave the fits themselves open.

Equation~\eqref{leading} gives the predicted index at every nonzero response. The sparse sign precludes a universal left tail. The zeros refute the universal nondegenerate index even with free normalization. The smaller-scale Gaussian laws are compatible with failure of variance-standardized normality. A stabilization theorem such as \cite[Theorem 2.3]{Pabst} requires a uniform moment of order greater than two for the insertion. In our range even the second moment of the original insertion fails this test, as shown in Section~\ref{sec:rare}.

Both exponents have antecedents. The logarithmic coface tail exponent in \cite[Theorem 1]{HJ} is $j-(j+1)/\gamma$ for a typical $j$-simplex and higher cofaces. Taking $j=0,1$ gives $-\alpha,-\nu$. Hirsch and Owada \cite[Proposition 3.1, Remark 3.2 and Theorems 3.3, 3.5]{HO} obtain an oldest-root clique mean proportional asymptotically to $u^{-\gamma}$, Poisson extremes and stable clique sums. Their variance bound $O(u^{1-3\gamma}\log^{m-3}(1/u))$ near zero for a rooted $m$-vertex clique, $m\ge3$, already singles out $2/3$ on integration. Their distance parameter corresponds to $\lambda$ here. We count unordered cliques. The expected crossing cost \eqref{cut} is $O(n^{2-\alpha})=o(n^\gamma)$, so the leading centered limit passes from anchored to induced counts. For joint normal approximation of clique counts in a lighter range see \cite{HOL}. For loops one also needs the rank of the triangle boundary map. Proposition~\ref{prop:cliques} distinguishes the fluctuations even after fitting the leading response with counts.

Coning, star unions and comparisons of ranks have precedents in \cite[proof of Proposition 14]{Siu}, \cite[Lemma 3.2]{Barmak} and \cite[Lemma 2.11 and Section 5]{HST}. We use the ordered Poisson representation of Last and Penrose \cite[Theorem 1.1]{LP}. Their chaos expansion \cite[Theorems 1.1--1.3]{Fock} identifies exact projections by expected differences. The main geometric task here is to approximate the \emph{conditional} change of an ambient rank accurately enough to see pairs after the first effect cancels.

Poisson approximation for rare tuples and stable limits for regularly varying nonnegative kernels are classical tools \cite{DDMS,DST,RST}. See also \cite[Lemma 3.5]{RS} on finite chaos expansions. In \cite[Theorem 7.8 and Remark 7.9]{DST} the direct stable result concerns indices below one and the authors discuss the additional centering issue. Our indices exceed one. We give the compensation, truncations and shared-point estimates for the changing kernels explicitly. For a fixed retained chaos one can also use the Poisson fourth moment theorem \cite[Corollary 1.3]{DVZ} after checking the variance and fourth cumulant. A Gaussian limit retaining half the variance occurs in a different geometric setting in \cite[Theorem 2.12]{KRT}.

For random grains, Surgailis \cite[Proposition 2 and Remark 5]{Sur} gives the fixed-intensity leading reduction and asks for the law when the first coefficient vanishes. We address that part of the question for the bounded homothetic grains and density tail specified below. The growing-intensity problem involves different comparisons. We prove one ordered overlap calculation for the two applications. In the graph the signed weight comes from two homology maps. In coverage the weights come from the Charlier expansion.

\section{The signed response}\label{sec:sign}
\subsection{Coning, cuts and mean densities}

Adding an apex over $L$ changes the first Betti number by \eqref{D}. Indeed the Mayer--Vietoris sequence for $X$ and the cone identifies the lost dimension with the image from $H_1 L$ and the gained dimension with the kernel in degree zero. For nonempty $L$ the extra map to the cone in degree zero vanishes on that kernel. For empty $L$ the apex is isolated and both terms are zero.

There is an exact two-vertex rule. Suppose two new vertices are adjacent and have links $L_1,L_2$ in the old complex $X$. The change from adding both is $D(X,L_1\cup L_2)$ with the \emph{simplicial union}. To see this, start with the join of the new edge and the common link, including the edge even when the common link is empty. Attach the cone on each $L_i$ along the cone from its own apex on the common link. Each gluing has contractible pieces and nonempty contractible intersection. The resulting part is acyclic and connected by Mayer--Vietoris, and meets $X$ in exactly the displayed union. The same sequence proves the assertion. Thus the incremental effect of the first vertex given the second is
\begin{equation}\label{union}
 D(X,L_1\cup L_2)-D(X,L_2).
\end{equation}
For example, let $X$ be an edge and each link a different endpoint. The four vertices form a square. Inducing on the union of the link vertices would include the old edge in the source, incorrectly giving change zero. Omitting the new edge also gives zero in this example.

Write $\norm{\cdot}_j$ for the $L^j$ norm and $C$ for finite constants which may change from line to line. They can depend on fixed model parameters and moment orders. We use the Poisson insertion identity, also for several distinct points. In a sum over ordered distinct points the expectation is the integral against product intensity with those points inserted into an independent copy. This follows on a finite region by conditioning on the count and canceling the falling factorial against the Poisson probabilities, then by exhaustion for nonnegative functions.

At a vertex of mark $t$ the full-line count of older neighbors is Poisson of mean
\begin{equation}\label{older}
 \beta t^{\gamma-1}\int_0^t v^{-\gamma}\dd v=\frac{\beta}{1-\gamma}.
\end{equation}
Charge a face to its youngest vertex. On a deterministic space-mark region of measure $m_0$, the sum over vertices there of any fixed power of one plus their older degree has $j$th moment at most $C_j(m_0+m_0^j)$ for every integer $j\ge1$. Expand by distinct vertices and apply the insertion identity. Each prescribed vertex adds at most one to each degree and H\"older's inequality bounds the products. In particular for the add-one difference $\Delta_z B_W$, link vertices and edges give
\begin{equation}\label{capmom}
 \norm{\Delta_z B_W}_j\le C_j\min(n,R),\qquad n\ge1 .
\end{equation}
The neighbor region has measure at most $C\min(n,R)$ by \eqref{older} and integration over younger marks. The bound persists with any fixed number of extra specified vertices, with a constant depending on that number. Count faces with a random link vertex at their youngest random vertex and bound faces on specified vertices separately.

Adding or deleting faces in an admissible order changes a Betti number by at most one per face. For $H_1$ only edges and triangles matter. To cut an interval of length $L\ge1$ from its exterior, every crossing clique has an edge crossing from its youngest vertex. Its other older completions cost a bounded factor in expectation by \eqref{older}. For marks $s<t$ put $a=\lambda s^{-\gamma}t^{\gamma-1}$. The expected crossing cost for faces through any fixed dimension is bounded by
\begin{equation}\label{cut}
 C\int_0^1\int_0^t a\min(L,a)\dd s\dd t\le C L^{1-p}.
\end{equation}
Indeed the endpoint inside lies within distance $a$ of an end. Substituting $s=tv$ and $q=\lambda v^{-\gamma}$ leaves the integral in $t$ of $q\min(L,q/t)$. This is $qL$ for $q\ge L$ and $q^2(1+\log(L/q))$ otherwise, integrated against $\alpha\lambda^\alpha q^{-1-\alpha}\dd q$ on $q\ge\lambda$. This proves the bound. If both ends have marks above $u$, even a cut between half-lines costs at most
\begin{equation}\label{youngcut}
 C\int_u^1 s^{-2\gamma}\int_s^1 t^{2\gamma-2}\dd t\dd s
 \le C R^{1-p}.
\end{equation}
These estimates also apply to the removed faces of a cone over a selected subcomplex, counting their bases. In general, when two pieces meet on a complex with at most $k$ vertices, the error in adding their first Betti numbers is at most $C(1+k)^2$ by the two adjacent homology groups of the intersection. When they share only an apex, addition is exact.

\begin{lemma}\label{lem:dens}
The limits $b,h$ exist, and for $L\ge1$, uniformly in the cap,
\begin{equation}\label{tile}
 |\E B_L-Lb|+\big|\E D(X_{[0,L]},Y_a)-Lh(a)\big|\le C L^{1-p}.
\end{equation}
The function $h$ is Lipschitz, $h(0)=0$, $h(1)=-b$, and $h(a)/a$ is strictly decreasing on $(0,1]$. In particular
\begin{equation}\label{monotone}
 h(a)\ge-ab,\qquad |h(a)|\le Ca .
\end{equation}
\end{lemma}
\begin{proof}
Partition a long interval into lengths $L$ with a remainder of expected cost $O(L+1)$. Cut the base and all cones on cut faces. By \eqref{cut} the limsup and liminf of either mean per length are within $C L^{-p}$ of the length-$L$ quotient. Sending $L$ to infinity proves existence and then \eqref{tile}. The same argument gives the component density $b_0$ and the two image rank densities $p_j(a)$ from $Y_a$ to $X$, $j=0,1$. Indeed the rank is the dimension of source cycles modulo their intersection with ambient boundaries. Each face added to the target and then, if applicable, to the source changes these dimensions by a bounded amount. Rescaling the old complex by $(x,u)\mapsto(ax,u/a)$ preserves intensity and the edge rule, so
\[
 h(a)=a b_0-p_0(a)-p_1(a).
\]
Changing a constant cap adds cone faces whose bases have youngest mark in the changed strip. The charge bound proves Lipschitz continuity. For monotonicity use the same rescaling on the entire complex, fixing the rescaled length. The source now runs to time one and the target to $1/a$. Enlarging the target increases the kernel weakly and decreases the image rank weakly. The rescaled quotient converges to $h(a)/a$.

For strictness put $T=1/a$. On one Poisson process in the rescaled coordinates compare two horizons $1\le T_1<T_2<\infty$, with the same source through time one. Place two nonadjacent source vertices in small boxes at marks near $3/4$, separated by more than $2\lambda$. Join them by a finite chain of points with marks in $(T_1,T_2)$ and steps strictly below $\lambda/T_2$. Every consecutive pair is adjacent. Require one point per box and no other point through $T_2$ touching any box occupant. This event has positive probability, since the possible neighbor region has width at most $C(1+v^{-\gamma})$ at mark $v$ and $T_2$ is finite. The two isolated source components contribute an additional kernel dimension at $T_2$. Place translated patterns in disjoint tiles in the interval. Simultaneous successes give independent kernel directions because their components are separate even at $T_2$. All other changes have the same weak sign. By linearity of expectation the gain per length is bounded below by a positive constant. Thus $T h(1/T)$ is strictly increasing. The endpoints follow from \eqref{D}, proving \eqref{monotone}.
\end{proof}

All convergence of these mean densities is locally uniform in $(\beta,\gamma)$ in the open range, by the same estimates with $p$ bounded away from zero and one. For fixed length the means are continuous by absence of ties at each fixed parameter and domination by polynomials in the count. Since
\begin{equation}\label{decay}
 |f(t)|\le C(1+|t|)^{-1-1/p},
\end{equation}
both integrals in \eqref{profile} converge and depend continuously on the parameters.

We record the approximation for varying caps. On an interval of length at most $C M$, $M\ge1$, select vertices below a deterministic cap $a(y)\in[0,1]$ of total variation $V_a$. The error between the expected cone change and $\int h(a(y))\dd y$ is at most
\begin{equation}\label{freeze}
 C(ML^{-p}+LV_a),\qquad 1\le L\le M.
\end{equation}
Cut into pieces of length $L$ and a possible shorter piece. Use \eqref{tile} and \eqref{cut}, with a bounded cost below unit length. Freezing at a block infimum costs at most $CL$ times the oscillation, by the youngest-mark bound between the two extreme constant caps. This applies to the integral as well. With two adjacent apices carrying caps $a_1,a_2$, the corresponding approximation to \eqref{union} is
\begin{equation}\label{freeze2}
 \int\big[h(\max(a_1,a_2))-h(a_2)\big]\dd y
 =\int\big[h(a_1)-h(\min(a_1,a_2))\big]\dd y .
\end{equation}
The error in \eqref{freeze2} satisfies \eqref{freeze} with the sum of the variations. Indeed represent each $D$ by a single auxiliary cone on its source and cut the underlying target and the bases of cone faces together. The target becomes a disjoint union, so the rank formula adds exactly across pieces. In the simplicial union, changed faces are covered by the two separate changes. After freezing, the two sources are nested in each block. Only then can the larger cap replace their union. The minimum inside $h$ in \eqref{clipped} comes from this identity.

\subsection{Strict signs at both ends of the threshold range}\label{sec:strict}

In this subsection measure distances in units of $\lambda$, so the intensity is $\lambda$. A finite pattern given by strict inequalities and marks bounded away from zero can be isolated with positive probability. Choose disjoint small boxes for its vertices. The union of all possible neighbor regions has finite measure since its width at mark $v$ is at most $C(1+v^{-\gamma})$. Prescribe one point in each box and exclude other neighbors. Tiling gives a lower bound on the expected number per original length with the factor $1/\lambda$. Independence of successes is unnecessary.

For a strict four-cycle put two young vertices near age one at $0,d_0$ with $d_0<1$ close to one. Choose $v>0$ so small that $v^{-1}>2v^{-\gamma}+2$. Put two old vertices near age $v$ at $-v^{-\gamma}+d_0/2$ and $v^{-\gamma}+d_0/2$. The old vertices see each other and each sees just the nearer young vertex. First take the young marks equal to one, then perturb into the interior. Isolated copies give $b>0$ for every threshold.

For small $\lambda$, place a younger middle point near age one at zero and two slightly older points at $\pm0.8$, with ages sufficiently close to one. The ends are nonadjacent and both touch the middle. Isolated copies contribute at least $C_0\lambda^2$ per original length to the kernel in \eqref{D} over a fixed positive interval of caps separating the ends from the middle. Here $C_0>0$ is uniform for $0<\lambda\le1$, by the three box probabilities and bounded excluded volume. The negative term has density at most $ab$ by scaling $Y_a$.

In fact $b=o(\beta^2)$ as $\beta\downarrow0$. Reveal vertices in increasing mark order. A positive increment needs two older neighbors, and is at most their number. In the full line the count $N$ has law \eqref{older}, so $N\ge3$ costs $O(\beta^3)$ per unit original length. If $N=2$, a gain in the restriction needs both vertices there, nonadjacent, and connected by a path in the earlier graph. This requires an edge to a further earlier vertex outside the neighborhood. Conditional on the root mark and its two full-line neighbors, the remaining earlier process outside is Poisson. The chance of such an edge is at most
\[
 1\wedge C\beta(v_1^{-\gamma}+v_2^{-\gamma})
\]
for the neighbor marks $v_i$. Their conditional distribution is independent of $\beta$ by spatial scaling. The average bound tends to zero by dominated convergence, also averaging the root mark. Using the full count before restricting covers any boundary loss. This proves the claim. Integrating over distance in \eqref{profile}, the positive contribution dominates since the separating cap interval has preimage of length proportional to $\lambda$ and $\int A=\beta/\gamma$.

For large $\lambda$, count each component at its oldest vertex. It must have an empty earlier neighborhood. At a fixed positive mark and interior relative position the void probability tends, as length tends to infinity, to $e^{-2\lambda/(1-\gamma)}$ by \eqref{older}. Bounded convergence and rescaling give the upper bound $a e^{-2\lambda/(1-\gamma)}$ on the kernel density. For a lower bound on $b$ use the four-cycle again, forbidding only additional common neighbors of the young edge, apart from the box requirements. At marks one and separation one their common-neighbor region has area
\[
 \int_0^1(2s^{-\gamma}-1)\dd s=2/(1-\gamma)-1 .
\]
By dominated convergence, for any $0<\epsilon<1$ we can choose $d_0$, the marks and then the boxes so the exclusion area including all boxes is at most $2/(1-\gamma)-1+\epsilon$, uniformly in the selected positions. Conditional on one point per box the outside remains Poisson. The designated edge lies in no triangle, so its coordinate vanishes on boundaries. Different successes give linearly independent cycles by their separate designated edges. Taking length to infinity first gives, for $\lambda\ge1$,
\[
 b\ge C_\epsilon\lambda^{-1}
       \exp\{-\lambda(2/(1-\gamma)-1+\epsilon)\}
\]
where we dropped a factor $\lambda^4$. On $|t|\le\lambda$ the response is $-b$. This beats the integrated kernel upper bound exponentially. Continuity proves the assertions about zeros. Monotonicity in the age cap gives no uniqueness assertion in the threshold.

\subsection{The overlap sign and the range of radius ratios}\label{sec:lens}

Set $H(t)=\int_t^\infty f(s)\dd s$ for $t\ge0$. By Lemma~\ref{lem:dens}, $f/A$ is nondecreasing on the positive half-line and starts at $-b$. The ratio is strictly increasing beyond $\lambda$. Thus $f$ increases strictly wherever it is negative beyond the plateau, and can change sign only once, from negative to positive. If $c\ge0$, a positive tail is necessary because of the negative plateau. Then $H(t)>0$ for $t>0$, since the tail past the sign change is positive and removing a negative initial segment increases $H(0)=c/2$. By \eqref{decay} the boundary terms vanish, giving
\[
  d=\frac{2\alpha}{1-p}\int_0^\infty t^{p-1}H(t)\dd t>0.
\] Also $H(t)/t$ is nonincreasing. Indeed $H(t)+t f(t)\ge0$ on the nonnegative tail, and on the negative part it is at least $c/2$ by monotonicity there.

For $D_0=|z_0|$ the sublevel set at $s$ of the maximum in \eqref{pair} has length
\[
 ((w+1)s-D_0)_+-((w-1)s-D_0)_+ .
\]
Integrating against its derivative gives
\begin{equation}\label{lens}
 -J(w,z_0)=(w+1)H(D_0/(w+1))-(w-1)H(D_0/(w-1))
\end{equation}
with second term zero at $w=1$. For $0\le D_0\le(w-1)\lambda$ the two plateau contributions give $J=-c$. For $c>0$ we have $J<0$ everywhere. For $c=0$ we have $J\le0$ with strict inequality exactly for $D_0>(w-1)\lambda$. Indeed the derivative of $yH(D_0/y)$ for $y>0$ is $H(t)+t f(t)$ at $t=D_0/y$. For $c=0$ this vanishes on the plateau and is strictly positive thereafter by strict increase while negative and positivity of $H$ on the remaining tail. Integrate over $w-1<y<w+1$, using the continuous limit at zero. For $c<0$ there is a positive part, and a negative part exists exactly if $h$ takes a positive value, by testing the positive tail of $f$ at $w=1$. Continuity gives positive measure to each strict sign.

For later use, with $\ell=1/p>1$, one has
\begin{equation}\label{far}
 |K_W(z,z')|/R,\ |J(w,z_0)|
 \le C(1+|z_0|/w)^{-\ell}.
\end{equation}
Indeed the same majorant holds with $|f|$ inside the full integral. For $D_0>w$, on $|t|\ge D_0/2$ integrate the tail of $A(t)$. On the complement integrate $\min(A(t),C(w/D_0)^{1+\ell})$, splitting at $D_0/w$. For $D_0\le w$ use $\int A$. This proves \eqref{far}, also giving continuity by domination on compact parameter sets. Every power at least one of this majorant is integrable against $M$, since integration in $z_0$ costs $O(w)$.

\section{Conditional insertion with the true age rule}\label{sec:cond}

Reveal the process by increasing mark. Given $\eta=\Pi|_{W\times(0,u)}$ write
\[
 F_W(z,\eta)=\E[\Delta_z B_W\mid\eta],\qquad
 J_W(z)=\int_{W,\,v<u} K_W(z,z')\hPi(dz').
\]
Here the insertion point $z$ is in the window. The function $F_W$ is defined at every finite past by averaging over a fresh Poisson process of marks above $u$. In particular $F_W(z,\varnothing)$ uses only the younger background. Although $a_z$ is the exact cap for younger points, for $v<u$ the true radius divided by $\lambda u^{-\gamma}v^{\gamma-1}$ is
\[
 (u/v)^{2\gamma-1}>1 .
\]
For example, at $\lambda=1$, $\gamma=3/4$, $u=(1/2)^4$ and $v=(1/4)^4$ the continued radius is $32$ and the true radius is $128$. An older point at distance $64$ lies beyond the entire younger neighborhood and still joins the insertion. We use artificial caps on the older strip only in comparisons with an explicit error bound.

\begin{proposition}[Conditional estimates]\label{prop:cond}
Uniformly in the interval, the location and $R\ge1$,
\begin{align}
 |F_W(z,\varnothing)-G_W(z)|&\le C R^\gamma,\label{empty}\\
 \E|F_W-G_W|^2&\le C R^{2-p}.\label{firsterr}
\end{align}
For $t=2$ throughout the heavy range, and also for $\nu\le t<2$ if $p<1/2$, there is $\epsilon>0$ such that
\begin{equation}\label{pairerr}
 \E|F_W-G_W-J_W|^t\le C_t R^{t-p-\epsilon}.
\end{equation}
For $p<1/2$ one can take $t>\nu$ with the exponent strictly below $\alpha$. At equality $p=1/2$ it is strictly below $\alpha$ for $t=2$.
\end{proposition}

\begin{proof}
Write $a_* = 1/(1-\gamma)=1+\ell$. All younger neighbors are in
\[
 I=W\cap[x-\lambda R^\alpha,x+\lambda R^\alpha].
\]
Every older point which can meet $z$ or any younger point of $I$ belongs to
\[
 \cO=\{(x',v)\in W\times(0,u): |x'-x|\le\lambda R^\alpha+
                    \lambda r u^{\gamma-1}\},\qquad r=v^{-\gamma}.
\]
This set has measure at most $2\lambda+2\lambda/(1-\gamma)$ by \eqref{older}. Put $k=\eta(\cO)$. It has bounded moments of all orders.

\smallskip\noindent\textit{Cutting the younger process.}
Divide $I$ into the core $|y-x|\le\lambda R$ and each side of the shells
$\lambda RT<|y-x|\le2\lambda RT$ with dyadic $T\ge1$, intersected with $I$. Give the core label $T=1$ also. On each piece $S$ use
\[
 M_0=RT,\qquad a_S=T^{-a_*},\qquad m_S=M_0 a_S=RT^{-\ell}.
\]
Then $|S|\le C M_0$, $a_z\le a_S$, $T\le R^p$, $m_S\ge1$. There are $O(\log(2R))$ pieces.

Let $F_S(\xi)$ be the mean increment for $z$ with the younger process on $S$ and just the specified older set $\xi$, retaining true adjacencies even if a specified vertex lies outside $S$. We claim
\begin{equation}\label{shared}
 \left|F_W(z,\eta)-\sum_S F_S(\eta|_{\cO})\right|
 \le C(1+k)^C R^{1-p}\log(2R).
\end{equation}
Remove only edges between younger vertices in distinct pieces or between a piece and the exterior of $I$, together with all cofaces. A crossing younger clique has a crossing edge from its youngest member. Use \eqref{youngcut}, bounding completions among the younger process by \eqref{older}. Every deleted face touches a younger vertex of $I$, so choices of specified vertices cost at most a polynomial in $1+k$, before and after insertion. After these cuts the rest consists of the exterior younger vertices and \emph{all} older vertices, with $z$ included in the after-state. The rest increment is bounded by $C(1+k)^C$ since $z$ has no exterior younger neighbor. Adjoin each piece including the shared set $\eta|_{\cO}$ and, in the after-state, $z$. Intersections are supported on at most $k+1$ vertices. The gluing bound following \eqref{youngcut} proves \eqref{shared}. This is a union of subcomplexes because each remaining face with a younger vertex in a piece uses only younger vertices there and specified vertices in the shared set. The exterior may have arbitrary first Betti number. In particular, no independence between piece homology and exterior homology has been assumed.

\smallskip\noindent\textit{Deleting specified vertices.}
For $z'$ older than $z$ put
\[
 L_S(z')=\min\left(m_S,\int_S a_{z'}(y)\dd y\right).
\]
For $\xi'\subset\xi$, $k'=|\xi|$, we have
\begin{align}
 |F_S(\xi)|&\le C(1+k')^C m_S,\nonumber\\
 |F_S(\xi)-F_S(\xi')|&\le C(1+k')^C
 \left(1+\sum_{z'\in\xi\setminus\xi'}L_S(z')\right).\label{delete}
\end{align}
Charge every changed face involving younger points to its youngest such vertex. For insertion it is below $a_z$, with a bounded mean number of older completions from the random process. Deleting one specified vertex in both complexes instead charges below $a_{z'}$. Faces on specified vertices alone cost a polynomial. Take the smaller of the deletion estimate and the sum of the two insertion bounds for each step, then telescope. This proof permits arbitrary fixed adjacencies among specified vertices, provided retained edges do not change and the rule toward the random younger process is preserved.

For $t\ge1$, $D_1\ge1$, integrating over $v<u$ gives
\begin{equation}\label{farS}
 \int_{|x'-x|>\lambda R D_1} L_S(z')^t\dd x'\dd v
 \le C_t R^{t-p} T^{1-\ell t}
           \min\{1,(D_1/T)^{-p}\}.
\end{equation}
Without a distance restriction omit the minimum. Indeed for $d'=|x'-x|$ the bound $C m_S(1+d'/(Tr))^{-a_*}$ follows from $|y-x|\le C RT$ and $r\ge R$, using the trivial $m_S$ up to a constant times $Tr$. Integration in $d'$ costs at most
\[
 C_t m_S^t Tr\min\{1,(R D_1/(Tr))^{1-a_*t}\}.
\]
Integrate against $\alpha r^{-1-\alpha}\dd r$, $r\ge R$, splitting at $R D_1/T$ if larger than $R$. Since $a_*t>\alpha$, this proves \eqref{farS}. The same bound controls the $t$th moment of the corresponding random sum on $\cO$, even multiplied by a fixed polynomial in $1+k$. Use $(\sum L_i)^t\le k^{t-1}\sum L_i^t$ for $k\ge1$, then insert one point and use the bounded moments of $k+1$.

\smallskip\noindent\textit{Zero and one specified older vertex.}
For $\xi=\varnothing$ or $\xi=\{z'\}$ with $z'$ adjacent to $z$, complete the younger process on $S$ by independent marks below $u$ on $S$. On this completed background use the true rule internally and the caps $a_z,a_{z'}$ toward the apices. The added points have mean count at most $C M_0u\le C$. Deleting them restores the desired graph exactly. Treat them as specified vertices in \eqref{delete}, allowing the prescribed adjacencies to the apices. Their adjacencies to younger random vertices obey the true rule. By \eqref{farS} at $t=1$, the cost in expectation is at most
\begin{equation}\label{complete}
 C(1+R^{1-p}T^{1-\ell}).
\end{equation}
This estimate includes faces mixing the restored older points and the younger process.

On the completed background with a single apex, the variation on $S$ is at most $C a_S$. In \eqref{freeze} take $L=(M_0/a_S)^\gamma$, giving error
\[
 C M_0^\gamma a_S^{1-\gamma}=C R^\gamma T^{\gamma-1}.
\]
If $L>M_0$, then $m_S\le M_0^\gamma a_S^{1-\gamma}$ and the direct charge bound suffices for both terms. Sum over the pieces, using $\ell>1$, $1-p<\gamma$ and
$\int_{W\setminus I}a_z\le C R(R^p)^{-\ell}\le C$. Equation~\eqref{shared} at empty past proves \eqref{empty}. Removing all older points in \eqref{shared} by \eqref{delete} and summing second norms in \eqref{farS} costs $O(R^{1-p/2}+\log(2R))$ in addition to the cut bound. Since $2\gamma<2-p$, this proves \eqref{firsterr}.

For two adjacent apices use \eqref{freeze2} with variation at most four and $L=M_0^\gamma$. Alternatively the incremental cost and its profile are bounded in mean absolute size by $C m_S$ by charging at $z$. Thus the approximation on the completed background costs $C\min(M_0^\gamma,m_S)$. For $T\le R^{p/2}$ the first term is at most $R^{(1+\gamma)/2}$, and for $T> R^{p/2}$ the second is at most $R^{1/2}$. With \eqref{complete} and the omitted tail, uniformly over the adjacent older point,
\begin{equation}\label{oneold}
 \left|\sum_S F_S(\{z'\})-G_W(z)-K_W(z,z')\right|
 \le C R^{1-\delta_0},\qquad \delta_0=(1-\gamma)/4 .
\end{equation}
Here the direct bound concerns a \emph{single} insertion given the other apex. Apart from the apex edge, every newly created edge or triangle contains a background neighbor of $z$, and in a triangle with two background vertices the youngest is such a neighbor. The deterministic increment in \eqref{freeze2} has absolute value bounded in the integrand by $2Ca_z$ using \eqref{monotone}. Neither argument charges the entire link of $z'$. This is why \eqref{oneold} is uniform even for $r/R$ arbitrarily large.

\smallskip\noindent\textit{Selecting a single old point and compensating.}
Take $t$ as in \eqref{pairerr}. Then $t>\alpha$ and $\ell t>\alpha$. Choose $0<\delta<\min(p/3,\delta_0/2)$ and $D_1=R^\delta$. Call points with $v<u$, $|x'-x|\le\lambda R D_1$ near. All are in $\cO$ and adjacent since the true radius is at least $\lambda R^\alpha$. Their number $N$ is Poisson of mean at most $C R^{\delta-p}$. First remove the far points from the pieces. Apart from the term $C(1+k)^C$ per piece, the $t$th moment of the total cost is $O(R^{t-p-\epsilon_1})$ for some $\epsilon_1>0$. For $T\le D_1^{1/2}$ the last factor of \eqref{farS} saves $D_1^{-p/2}$. Above this use $T^{1-\ell t}$ and sum norms geometrically.

Compare now with $G_W$ plus the raw sum of near $K_W$ weights. On $N=0$ use the empty calculation, on $N=1$ use \eqref{oneold}, and on $N\ge2$ bound the absolute error by $C(1+N)^C R$ using \eqref{delete}, $\sum m_S\le C R$ and \eqref{far}. The resulting $t$th moment is bounded by
\begin{equation}\label{near}
 C\left(R^{t\gamma}+R^{t(1-\delta_0)+\delta-p}
                      +R^{t+2\delta-2p}\right).
\end{equation}
Here every fixed polynomial moment restricted to $N\ge2$ is $O(R^{2\delta-2p})$ by the Poisson series.

The absolute compensator is bounded by $\int_{v<u}|K_W|\dd x'\dd v\le C R^{1-p}$ by \eqref{far}. Subtract the deterministic compensator of the near sum and add the far compensated sum. For this last sum the $t$th moment is bounded by $C_t$ times the integral of $|K_W|^t$ by \eqref{martineq} below. This integral is at most $C_t R^{t-p}D_1^{-p}$, by the same distance integration as \eqref{farS} with $T=1$ and decay exponent $\ell t>\alpha$. This brings in \emph{all} older points in $J_W$, including those outside $\cO$. Finally $t\gamma<t-p$ since $t>\alpha$, $t(1-p)<t\gamma$, $t\delta_0>\delta$ and $2\delta<p$. Thus the cut cost, logarithms and \eqref{near} all give strict savings. For $p\le1/2$, at $t=\nu$ the target exponent $t-p$ equals $\alpha$. The strict gaps persist for $t$ sufficiently close to $\nu$, proving the last assertion.
\end{proof}

One consequence measures the exact loss from truncating the older point. Let $R\to\infty$ and $\operatorname{dist}(x,\partial W)/R\to\infty$. Put $\dot F_W=F_W-\E F_W$ and let $J_{W,E}$ restrict the compensated sum to shapes $(w,z_0)\in E$ for any fixed Borel set $E$. Then
\begin{equation}\label{shapeenergy}
 R^{p-2}\E|\dot F_W-J_{W,E}|^2\ \longrightarrow\ \frac1\alpha\int_{E^c}J^2\dd M .
\end{equation}
Indeed centering \eqref{pairerr} at $t=2$ makes $\dot F_W-J_W$ negligible in this norm. At fixed $z$ the older intensity in shape variables under \eqref{pair} is $R^{-p}\dd M/\alpha$ on $x+Rz_0\in W$, since $dx'=R\dd z_0$ and $dr=R\dd w$. The isometry for the omitted shapes and \eqref{far} now give the limit by dominated convergence.

\subsection{Checking the responses by ordinary insertions}\label{sec:palm}

The preceding estimates concern a conditional expectation. The following check also gives a direct meaning to the two profiles on an unconditioned background.

\begin{lemma}\label{lem:palm}
Let $R\to\infty$ with $z$ in the window and suppose the endpoints of $(W-x)/R$ converge in the extended reals to the endpoints of an interval $I_0$. Then
\[
 R^{-1}\Delta_z B_W\ \longrightarrow\ \int_{I_0}f(t)\dd t
 \quad\text{in }L^2 .
\]
For a second prescribed point in the window at $x+Rz_0$ with radius $Rw$, fixed $w\ge1$ and $z_0$, the mixed second difference divided by $R$ converges in $L^2$ to
$-\int_{I_0} f(\max(|t|,|t-z_0|/w))\dd t$ for distinct points.
\end{lemma}
\begin{proof}
For the pair the apices are adjacent eventually since their threshold divided by $R$ is $\lambda w R^p$. Use \eqref{D} and \eqref{union} on the same ordinary background. For one link replacing the actual older part by the cap affects a bounded expected number of older vertices and older-only edges by \eqref{older}. Mixed link edges are bounded in expectation by
\[
 C R u^{1-\gamma}\int_u^1 v^{2\gamma-2}\dd v=O(R^{1-p}),
\]
by integrating the eligible younger vertex and its partners older than $u$. The continued cap is a subset on this strip. Apply the estimate to each link separately, also bounding changes of the simplicial union. Constants here may depend on fixed $w,z_0$.

Cut the target at the ends of $W\cap[x-LR,x+LR]$ for fixed large $L$, at cost $O_L(1+R^{1-p})$ by \eqref{cut}. After cutting, cone changes add across parts. The exterior source vertices and edges there cost at most $C R$ times the tail integral of the two scaled caps, by charging at the youngest vertex. This tends to zero relative to $R$ as $L\to\infty$. Cut the retained part into lengths $\sqrt R$ and freeze the caps as in \eqref{freeze2}. The expected absolute discrepancy from the frozen block sum is $o_L(R)$ for fixed $L$, and the error of its expectation from the profile integral is of the same order. Independent block costs have second moments $O(R)$ by the face bound, so the sum has variance $O_L(R^{3/2})$. Taking limits gives first-mean convergence, upgraded by the uniform fourth moment after division by $R$ from \eqref{capmom}. Subtracting the individual effects gives the asserted mixed limit. Conditioning the base first on an event of probability tending to one preserves these $L^2$ limits to constants. In particular this applies to an empty fixed multiple of $R$ in space for marks below $u$, whose excluded intensity is $O(R^{-p})$. Conditional averaging over the younger points then contracts the second norm.
\end{proof}

\section{Compensation and the ends of the interval}\label{sec:mean}

The predictable representation and its norm bounds are
\begin{align}
 B_n-\E B_n &=\int_W F_W\dd\hPi,\qquad
 \Var B_n=\int_W \E F_W^2\dd x\dd u,\label{mart}\\
 \E\left|\int L\dd\hPi\right|^t&\le C_t\int\E|L|^t\dd x\dd u,
 \qquad 1\le t\le2 ,\label{martineq}
\end{align}
where $L$ depends only on the earlier marks and the test point. For completeness, at time $u$ average $B_n$ over the independent future above $u$ with the revealed configuration held fixed. A new point gives jump $F_W$. Between jumps the conditional mean is absolutely continuous with derivative $-\int_W F_W((x,u),\eta)\dd x$ almost everywhere. Indeed for a fixed revealed configuration expand the Poisson average in the count of future points. Each term integrates over a product of mark intervals $(u,1]$. The derivative of the void factor contributes the no-insertion part and the moving lower endpoints contribute the inserted part with opposite sign. Polynomial count bounds times the factorial denominators make the summed absolute derivative integrable even at the ends. Integration proves \eqref{mart}. For $1<t\le2$ apply the chain rule between jumps to the compensated integral process $M$ with integrand $L$, using
\[
 |a+b|^t-|a|^t-t|a|^{t-2}ab\le C_t|b|^t
\]
with derivative zero at zero. The linear terms have expectation zero by the insertion identity and predictability. Compensating the sum of remainders proves \eqref{martineq}, with equality and constant one at $t=2$. One can first stop at bounded counts and use bounded integrands, then pass by truncation and the inequality. At $t=1$ the triangle inequality gives constant two.

Put
\begin{equation}\label{U}
 U_n=B_n-\E B_n-\int_W G_W\dd\hPi,\quad
 T_W=cR-G_W,\quad D_n=\int_W T_W\dd x\dd u .
\end{equation}
The clipped residual $U_n$ is square integrable since $|G_W|\le Cn$ and $B_n$ has all moments. The exact unclipped identity is
\begin{equation}\label{identity}
 B_n-\E B_n=cS_n+U_n+D_n-\int_W T_W\dd\Pi .
\end{equation}
In particular the last integral is \emph{uncompensated}.

\begin{lemma}\label{lem:ends}
We have
\begin{equation}\label{tail}
 D_n=d n^{1-p}+O(1),\qquad \int_W |T_W|\dd x\dd u=O(n^{1-p}),
 \qquad \E\left|\int_W T_W\dd\Pi\right|^p=O(\log^2(2n)).
\end{equation}
Moreover \eqref{mean} holds.
\end{lemma}
\begin{proof}
The missing length after integrating over $x$ is $\min(n,R|t|)$, so
\[
 D_n=\int_\R f(t)\int_1^\infty\alpha R^{-\alpha}\min(n,R|t|)\dd R\dd t.
\]
Extending to zero costs $O(1)$ by \eqref{decay}. Splitting at $n/|t|$ gives \eqref{profile}, also giving the absolute bound with $|f|$. Alternatively $T_W=R[H(x/R)+H((n-x)/R)]$. Since $|H(s)|\le C(1+s)^{-1/p}$, subadditivity of the $p$th power bounds the last expectation by
\[
 \int_W|T_W|^p\dd x\dd u
 \le C\int_1^n R^{-1}\log(1+n/R)\dd R+
 C n\int_n^\infty R^{-2}\dd R .
\]
Thus the raw sum is negligible in probability on every positive power scale.

To compute the mean, retain only $R\le X$ for $X\ge1$. The retained mean differs from $n b_X$, its density times length, by $O(X^{1-p})$ uniformly in $n$, by tiling with \eqref{youngcut} at $u=X^{-\alpha}$. Restore the other vertices in decreasing mark order. At its restoration each vertex sees only its younger background. The insertion identity therefore gives the integral of $F_W(z,\varnothing)$ over $R>X$ as the expected change. By \eqref{empty},
\[
 \E B_n=n b_X+\int_{W,R>X}G_W\dd x\dd u
                  +O(X^{1-p}+n X^{\gamma-\alpha}).
\]
Divide by $n$ and let $n\to\infty$ at fixed $X$ using \eqref{tail}. This gives
$b=b_X+c\int_{R>X}R\dd u+O(X^{\gamma-\alpha})$. Subtracting, the omitted $|T_W|$ integral for $R\le X$ is $O(X^{1-p})$ by the missing-length calculation. Consequently
\begin{equation}\label{bias}
 \E B_n-nb=-D_n+O(X^{1-p}+n X^{\gamma-\alpha}).
\end{equation}
Take $X=n^{1/(2-\gamma)}$. The error exponent is below $1/\nu$ since
$2-\gamma-(1-p)(1+2p)=p^2(1+2p)/(1+p)>0$.
For $p\ge1/2$ it is also below $1/2$. This proves \eqref{mean}.
\end{proof}

It follows that
\begin{equation}\label{transfer}
 B_n-nb-cS_n=U_n+\op(s_n).
\end{equation}
Above $2/3$ with $d\ne0$ this replacement cannot hold with an $o(s_n)$ first absolute moment since the means differ by order $n^{1-p}$.

Here is a short proof of the leading limit. From \eqref{firsterr}, Jensen's inequality and \eqref{martineq},
\begin{equation}\label{short}
 \E|U_n|^t=O(n)\quad\text{if}\quad
 \alpha<t\le2,\quad t(2-p)/2<\alpha .
\end{equation}
Such $t$ exist. The integrability condition is exactly that for $R^{t(2-p)/2}$. By \eqref{identity} and \eqref{tail}, the first norm of the error about $cS_n$ is $O(n^{1/t}+n^{1-p})=o(n^\gamma)$, since $\gamma-(1-p)=p^2/(1+p)$. The exponent of $S_n/n^\gamma$ is \eqref{driver} with lower cutoff $n^{-\gamma}$. The integrand uses a quadratic bound at zero and a linear bound at infinity. This proves \eqref{leading}. For $p<1/2$ we have
\[
 \alpha<1/(1-p)<2\alpha/(2-p)<\nu .
\]
Thus \eqref{short} already gives $U_n=o_{L^1}(n^{1-p})$ by choosing $t$ between the middle terms. Together with \eqref{identity} and \eqref{tail} it proves the drift \eqref{drift} at a zero, even $\PP(B_n>\E B_n)\to1$. It does not reach the pair scale.

\subsection{Actual variance and rare loss of all loops}\label{sec:rare}

Define
\[
 g(a,r)=\int_0^1 f((y-a)/r)\dd y,\qquad 0\le a\le1,\quad r>0 .
\]
In \eqref{mart} substitute $x=na$, $R=nr$. By \eqref{firsterr}, $F_W/n\to g(a,r)$ in second mean at each fixed $a,r$. The squared majorant in expectation is $C\min(1,r)^2$ by \eqref{capmom} and Jensen, with zero extension for $r<1/n$. Hence
\begin{equation}\label{rawvar}
 n^{\alpha-3}\Var B_n\longrightarrow V=
 \int_0^1\int_0^\infty g(a,r)^2\alpha r^{-1-\alpha}\dd r\dd a>0.
\end{equation}
Indeed $g=-b$ for $r\ge1/\lambda$. The linear Poisson projection accounts asymptotically for the whole variance. Its kernel is $\E F_W=\E\Delta_z B_W$ by testing \eqref{mart} against deterministic compensated integrals. The same dominated limit applies to $(\E F_W/n)^2$. Since $3-\alpha>2\gamma$, \eqref{leading} proves the standard deviation assertion. Even when $c=0$ a uniform second-moment bound averaged over the mark of a central insertion is impossible. For $R\ge n/\lambda$ the new vertex sees everyone and the increment is $-B_n$.

Macroscopic degrees from a few exceptional vertices also govern large deviations for edge counts in related models \cite[Theorem 1.1]{Excess}. Here the signed response can vanish in the interior at sublinear scales and still retain an atom at total loss of first homology.

\begin{proposition}[Large deviations on the first scale]\label{prop:rare}
Let $0<l_n\le n$, $n^\gamma/l_n\to0$ and $l_n/n\to a_0\in[0,1]$. Define
\[
 g_{a_0}(a,r)=
 \begin{cases}cr,&a_0=0,\\ g(a,a_0r)/a_0,&a_0>0.\end{cases}
\]
For any Borel continuity set $E$ of the indicated image measure bounded away from zero,
\begin{equation}\label{rare}
 \frac{\PP((B_n-\E B_n)/l_n\in E)}{n l_n^{-\alpha}}
 \longrightarrow
 \int_0^1\int_0^\infty \one_E(g_{a_0}(a,r))\alpha r^{-1-\alpha}\dd r\dd a .
\end{equation}
In particular, for deterministic $0\le t_n=o(n)$,
\begin{equation}\label{none}
 \PP(B_n\le t_n)\sim\PP(B_n=0)\sim\PP(X_W\text{ contractible})
 \sim \lambda^\alpha\frac{2(2^{\alpha-1}-1)}{\alpha-1}\,n^{1-\alpha}.
\end{equation}
\end{proposition}
\begin{proof}
Divide probabilities by $\delta_n=n l_n^{-\alpha}\to0$. For each $\epsilon>0$, \eqref{short} bounds the divided probability of $|U_n|>\epsilon l_n$ by $C_\epsilon l_n^{\alpha-t}\to0$. In the integral of $G_W$ keep $R>\eta l_n$, $\eta>0$. The omitted variance divided by $l_n^2$ is at most $C\delta_n\eta^{2-\alpha}$ by $|G_W|\le C R$. The kept count is Poisson of mean $\delta_n\eta^{-\alpha}$ for large $n$. The compensator divided by $l_n$ is $O(\delta_n\eta^{1-\alpha})$. Multiple points have probability $O_\eta(\delta_n^2)$. For one point use $x=na$, $R=l_n r$. Its weight divided by $l_n$ tends to $g_{a_0}(a,r)$ for each interior $a$, by \eqref{decay}. This gives the formula on the retained band by dominated convergence. For rigor apply upper and lower bounds with $\epsilon$-enlargement and erosion of $E$ at continuity radii, then send $\eta$ to zero by Chebyshev and $\epsilon$ to zero. The image measure is finite away from zero by $|g_{a_0}|\le Cr$. When $c=a_0=0$ the conclusion gives zero at this speed.

For $a_0=1$, \eqref{monotone} implies $g\ge-b$, with equality precisely when $\lambda r\ge\max(a,1-a)$. Use \eqref{rare} at $l_n=n$ on $(-\infty,-b+\epsilon]$, taking continuity values $\epsilon\downarrow0$ after the limit in $n$. Since $\E B_n/n\to b$ this bounds the limsup for $B_n\le t_n$ by the mass of the plateau. It is $\int_0^1(\lambda/\max(a,1-a))^\alpha\dd a$, giving the constant in \eqref{none}. A vertex meeting this radius condition sees every mark by \eqref{rule} and makes $X_W$ a cone. Such vertices have Poisson count of mean exactly that mass times $n^{1-\alpha}$ for large $n$. Their occurrence gives the matching lower bound for contractibility. This handles the atom without applying \eqref{rare} at a discontinuity. In particular, conditionally on $B_n=0$, with probability tending to one there is exactly one vertex meeting the displayed sufficient radius condition, since multiple occurrences have probability $O(n^{2-2\alpha})$.
\end{proof}

\section{Ordered Poisson overlaps}\label{sec:tuple}

We give the common probabilistic argument before completing the graph proof. A point has center $x\in\R^D$ and size $r>0$, with Poisson intensity $dx\,l(r)\dd r$, where $l(r)\sim c_l r^{-1-\alpha}$, $c_l>0$, $1<\alpha<2$, $p=\alpha-1$. We use locally finite size measures away from zero. A tuple is ordered by $r_1<\dots<r_q$. Its compensated integral $I_q(K)$ integrates $K$ against the product of compensated point measures off all diagonals, in this order region only. In particular
\begin{equation}\label{iso}
 \E I_q(K)=0,\qquad
 \E I_q(K)^2=\int_{\rm ord} K^2\dd\Lambda^q,\qquad
 \E|I_q(K)|\le 2^q\int_{\rm ord}|K|\dd\Lambda^q ,
\end{equation}
where $\Lambda$ is the intensity and the bounds use the respective integrability hypotheses. Different orders are orthogonal. For bounded kernels on finite regions expand each differential as point measure minus intensity. The insertion identity cancels singleton variables, leaving only pairwise matches across the two tuples for the second moment. Strict order forces the identity match, with no factorial. The absolute bound follows by expanding all $2^q$ terms. Approximation gives \eqref{iso} in general. In particular one can integrate in decreasing size order predictably with the smallest size as the outer variable.

Use coordinates
\begin{equation}\label{tuplecoords}
 x_1=n^{1/D}a,\quad r_1=r,\quad
 x_i=x_1+r^{1/D}z_i,\quad r_i=rw_i\quad(2\le i\le q).
\end{equation}
Write $\omega=(w_i,z_i)_{i\ge2}$ with $1<w_2<\dots<w_q$. Set
\[
 dM_q=c_l^q\prod_{i=2}^q w_i^{-1-\alpha}\dd w_i\dd z_i,\qquad
 \nu_q=1+qp .
\]
For $q=1$ the shape space has one point with mass $c_l$. Let $E_L$ restrict all $w_i,|z_i|$ to at most $L$. A factor $r^{2(q-1)}$ from the other centers and sizes gives ordered intensity
\begin{equation}\label{jacobian}
 (1+o(1))n\dd a\,r^{-1-\nu_q}\dd r\dd M_q,\qquad r\to\infty ,
\end{equation}
uniformly in the ratios. This is exact on the Pareto part when the density is an exact power.

\begin{lemma}[Bounded shapes]\label{lem:tuple}
Restrict to $E_L$ and $a$ in a fixed bounded set. Suppose $|K_n|\le C_L r$ and $K_n/r\to k(a,\omega)$ for almost every $(a,\omega)$ whenever $r\to\infty$, $r/n\to0$. Use the following truncations, with $k$ integrated over the prescribed center and shape sets.
\begin{enumerate}
\item For $qp<1$, put $b_n=n^{1/\nu_q}$. On $\epsilon b_n\le r\le H b_n$ with $0<\epsilon<H<\infty$, $I_q(K_n)/b_n$ converges to the centered Poisson integral of $\rho k$ with intensity $\dd a\,\rho^{-1-\nu_q}\dd\rho\dd M_q$ on $\epsilon\le\rho\le H$.
\item For $qp=1$, on $r_0\le r\le\sqrt n$ for fixed sufficiently large $r_0$, $I_q(K_n)/\sqrt{n\log n}$ converges to a centered normal variable of variance $\tfrac12\int k^2\dd a\dd M_q$.
\end{enumerate}
Both conclusions hold jointly for finite lists of such kernels of the same order with the same limiting noise.
\end{lemma}
\begin{proof}
For any fixed moment of $h$ rows of $q$ slots each, expand the compensated differentials. A partition identifying slots represents a product intensity integral over the distinct points. A block cannot contain two slots from one row. Each nonsingleton block must use point measures throughout. Each singleton can use either differential and cancels by opposite signs. The insertion identity proves this rule for bounded finite restrictions, sufficient here. Split a partition into connected groups of rows, joining rows that share a point. Different groups factor. Equivalently the cumulant of order $h$ is the sum for connected partitions, by the moment-cumulant identity. The first cumulant is zero.

In a connected group of $h\ge2$ rows, with $v$ distinct points, $q\le v\le qh/2$. If the smallest size is in $[B,2B]$, all sizes are comparable to $B$ and all centers within $C_{L,h} B^{1/D}$ of the first by connectivity. One center ranges over volume $O(n)$, each additional one over $O(B)$, and each size costs $O(B^{-\alpha})$ in measure. Thus the intensity cost is
\begin{equation}\label{connected}
 C_{L,h} n B^{-1-vp}.
\end{equation}

On the first band use the bounded normalized weights. For $v>q$ the cost is $O(b_n^{-(v-q)p})$. For $v=q$ all rows use the same ordered tuple, with only one admissible identification. Its contribution tends by \eqref{jacobian} and dominated convergence to the integral of $(\rho k)^h$. These are precisely the cumulants of a centered compound Poisson integral for $h\ge2$. Its jumps are bounded and the intensity finite, so its moments determine its law. In particular the centering survives even for signed weights. Equivalently in the raw sum expanded into compensated and intensity differentials, each centered projection retaining $j$ points, $1\le j<q$, has normalized squared norm $O(b_n^{-(q-j)p})$. Indeed two copies share $j$ points and \eqref{connected} applies with $v=2q-j$, allowing finitely many orderings. Only the mean needs to be subtracted from the raw sum on this band.

For the second band, \eqref{iso} and \eqref{jacobian} reduce the normalized variance to a logarithmic average. Put $r=n^\theta$ with $0<\theta\le1/2$ and use dominated convergence, extending by zero below $r_0$. This gives the factor $1/2$. For $h>2$ the unnormalized connected contribution on a dyadic scale is at most $C n B^{h-1-vp}$ by \eqref{connected}. Here $h/2-1\le h-1-vp\le h-2$. Summing to $\sqrt n$ gives $O(n^{h/2})$, negligible compared with $(n\log n)^{h/2}$. The Gaussian moments determine the law. Linear combinations give both joint assertions.
\end{proof}

The upper cutoff in the second assertion needs a first-moment justification in each application. Computing the variance all the way to sizes of order $n$ would give twice the logarithmic range.

\section{The independent second law}\label{sec:finish}

\subsection{Integrable conditional errors}

For $p>1/2$, $2-p<\alpha$ and \eqref{firsterr} is integrable in $u$. At fixed $u>0$ insert at the origin in the full line. The link is finite almost surely by the finite neighbor intensity. Once its vertices are present, the kernels from its homology to growing ambient complexes increase. Any relation holding in the full complex has a finite chain witness, including the path witnesses in degree zero. A basis of the eventual kernels therefore suffices for equality on every interval containing a sufficiently large random interval. The add-one difference stabilizes. The full-link face count in \eqref{capmom} gives $L^2$ convergence. Conditioning on the entire full-line older process gives the same conditional expectation for the restricted difference as conditioning on the restricted past, by independence. Conditional contraction then gives convergence to a stationary limit $F_\infty(x,u)$, defined by averaging the stabilized difference given the full past. For a jointly predictable version take the limit of the conditional averages in intervals of integer half-length centered at $x$, setting it to zero on failure. The finite link majorant and conditional dominated convergence justify this version at each fixed $(x,u)$. Also $G_W\to cR$ as both ends recede. Define
\begin{equation}\label{integrable}
 \Sigma=\int_0^1\E\big[\mathbf L(0,u)\mathbf L(0,u)^{\mathsf T}\big]\dd u,
 \qquad \mathbf L(x,u)=\mathbf F_\infty(x,u)-\mathbf c u^{-\gamma}.
\end{equation}

For a scalar contrast, \eqref{mart} and dominated convergence after $x=na$ give the corresponding variance limit per length for $U_n$. Here and below the scalar notation for a contrast uses the same linear combination of the integrands. To prove normality, integrate the stationary limit over $W$ with respect to $\hPi$. The squared difference from $U_n$, divided by $n$, tends to zero by isometry and the same domination. Partition into blocks of fixed length $L$ and a remainder. The residual computed on each induced block has its own integrand even in the full filtration. Compare their sum with the stationary integral by the same isometry. The mean squared error per length tends to zero as $n\to\infty$ and then $L\to\infty$, since the error on each full block divided by $L$ has the preceding limit, and the remainder costs $O(L/n)$ after division by $n$. At fixed $L$ the full blocks are independent identically distributed centered variables with finite second moments. Their CLT, then the variance limit as $L\to\infty$, give
\[
 \mathbf U_n/\sqrt n\Rightarrow \cN(0,\Sigma),\qquad
 n^{-1}\Cov(\mathbf U_n)\to\Sigma .
\]

\subsection{Reduction to pairs and removal of cutoffs}

For $p\le1/2$ put
\begin{equation}\label{Q}
 Q_n=\int_W J_W(z)\hPi(dz)
 =\int_{z,z'\in W,\,v<u}K_W(z,z')\hPi(dz')\hPi(dz).
\end{equation}
There is exactly one ordering. By Proposition~\ref{prop:cond} and \eqref{martineq}, taking the indicated integrable exponent $t$,
\begin{equation}\label{approx}
 \norm{U_n-Q_n}_t=O(n^{1/t})=o(s_n).
\end{equation}
At criticality $t=2$ and the logarithm gives the saving.

Apply Lemma~\ref{lem:tuple} with $D=1$, $q=2$, $r_1=R$, $\omega=(w,z_0)$ and $c_l=\alpha$. Thus the ordered intensity is
\begin{equation}\label{pairmeasure}
 dx\, R^{-1-\nu}\dd R\dd M .
\end{equation}
Here $x\in W$ and the second center must also be in $W$. The factor $R^2$ from $(r,x')$ in \eqref{pairmeasure} and the signed displacement $z_0$ account for the entire pair, with no extra factor two. Include this second indicator in the kernel. For $x=na$ with $0<a<1$ and fixed shape, $K_W/R\to J$ whenever $R/n\to0$, by \eqref{far} and the defining integral. The indicator tends to one. Convergence is common to all finitely many coordinates.

For $\nu<2$ take $b_n=n^{1/\nu}$. By \eqref{far}, \eqref{iso} and \eqref{pairmeasure}, the omitted lower and upper parts have bounds
\begin{align}
 \E|Q_n(R<\epsilon b_n)|^2&\le Cn(\epsilon b_n)^{2-\nu},&
 \E|Q_n(R>H b_n)|&\le Cn(H b_n)^{1-\nu}.\label{split}
\end{align}
Here restrictions refer to the smallest radius. For example the two integrals in the bounds are proportional to $n\int_1^{\epsilon b_n}R^{1-\nu}\dd R$ and $n\int_{H b_n}^\infty R^{-\nu}\dd R$ when the cutoffs exceed one. In the intervening range the first norm divided by $b_n$ for shapes outside $E_L$ tends uniformly to zero as $L\to\infty$ at fixed $\epsilon,H$, by integrability of \eqref{far}. This proves convergence in law of $Q_n/b_n$ to the stable vector in \eqref{stable}. Indeed the limiting small jumps converge in second mean and the large jumps and their compensators in first mean by the same integrals. The exponent is absolutely convergent using $|e^{it}-1-it|\le C\min(t^2,|t|)$, and homogeneous of degree $\nu$ by radial scaling. This defines a centered strictly stable law. The bounds at $\epsilon=H=1$ give $\E|Q_n|=O(b_n)$.

For $\nu=2$ drop $R>\sqrt n$ at first norm cost $O(\sqrt n)$ by the upper bound in \eqref{split}. On $1\le R\le\sqrt n$ the variance is $O(n\log n)$ and its part outside $E_L$ is at most $C n\log n$ times the integral of the squared majorant in \eqref{far} over $E_L^c$. This tends to zero after normalization and $L\to\infty$. Bounded radii cost $O(n)$ in variance. Lemma~\ref{lem:tuple} proves the critical Gaussian law, and $\E|Q_n|=O(\sqrt{n\log n})$. In both rows \eqref{approx} transfers convergence and first-norm bounds to $U_n$.

\subsection{Joint convergence and nondegeneracy}

Truncate $S_n$ to $R>\epsilon n^\gamma$. The discarded variance divided by $n^{2\gamma}$ is at most $C\epsilon^{2-\alpha}$. For $p\le1/2$ the fixed-cutoff approximations above use only radii up to a constant times $n^{1/\nu}$ or $\sqrt n$, hence are independent of this truncated sum for large $n$. For $p>1/2$ use fixed blocks. Replace each centered block residual by its conditional expectation given that block's points of radii at most $\epsilon n^\gamma$. For fixed block length the $L^2$ error tends to zero by martingale convergence. The centered errors on different blocks are independent, so the summed squared error is $o(n)$. The new approximations again use disjoint radius sets from the truncated driver. Passing through the approximation limits and finally sending $\epsilon$ down to zero proves independence, for instance by factorization of joint characteristic functions. Equation~\eqref{transfer} proves \eqref{joint}. The established first moments and \eqref{identity} give \eqref{L1}.

For $p\le1/2$, if a contrast of $\mathbf J$ vanishes almost everywhere it vanishes by continuity even at $w=1$. Equation~\eqref{lens} gives, for $z_0>0$,
\begin{equation}\label{inverse}
 J_i(1,z_0)=-2\int_{z_0/2}^\infty f_i(t)\dd t,\qquad
 \partial_{z_0}J_i(1,z_0)=f_i(z_0/2).
\end{equation}
The contrast of the $f_i$ must vanish. Each $f_i$ is $-b_i$ through $\lambda_i=\beta_i/2$ and strictly larger thereafter by \eqref{monotone} and $b_i>0$. Subtracting the plateau identity on $(\lambda_1,\lambda_2)$ eliminates the first coefficient. Continue across the successive intervals and the last unbounded interval. Thus there is no null contrast. This recovers a response from a pair kernel with its shape variables observed. It gives no inverse from an unlabelled stable law to the kernel.

For $p>1/2$ take the largest active index $i$ of a contrast with coefficients $v_j$. Use the strict four-cycle of Section~\ref{sec:strict} at $\beta_i$. Expand its distances until the last required edge enters strictly between $\beta_{i-1}$ and $\beta_i$, taking $\beta_0=0$. This is possible since all edge thresholds scale with the distances and the diagonals remain absent at $\beta_i$. Choose four small disjoint boxes preserving the inequalities and keeping marks bounded below. The full configuration gives the contrast $v_i$ at the level of first Betti numbers. Every proper subset gives zero.

Place periodic copies of these boxes far enough apart to preclude edges between possible occupants of different copies at $\beta_m$. Expose the exterior of all boxes. A copy is protected if the exterior has no possible neighbor at $\beta_m$. By the finite possible neighbor measure the expected number of protected copies is at least a positive constant times $n$ for large $n$. Reveal unprotected contents. On protected copies reveal whether each box has at most one point, exposing the entire copy on failure. This simultaneous success has fixed positive probability. On success use independent pre-sampled locations and marks in the boxes, leaving independent Bernoulli occupancies with probabilities in $(0,1)$. Conditional on the information revealed, the contribution to the contrast of $\mathbf U_n$ on each surviving copy is $v_i$ times the product of four indicators plus an affine function of them. The degree-four centered product component has variance $v_i^2$ times the product of the four Bernoulli variances, and is orthogonal to all lower-degree polynomials. Summing conditional variances and averaging gives a positive linear lower bound. This proves positive definiteness of \eqref{integrable}.

In the stable case $\int|\scal{\xi}{\mathbf J}|^\nu\dd M$ is continuous and strictly positive on the unit sphere. Its minimum is positive. Taking real parts in \eqref{stable} bounds the characteristic function in modulus by $\exp(-C_0\norm{\xi}^{\nu})$ for some $C_0>0$. Fourier inversion with polynomial frequency weights gives a smooth density, as also holds in the Gaussian rows. Section~\ref{sec:lens} proves the jump assertions. This finishes Theorem~\ref{th:joint}.

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
At a zero of $c$, apply \eqref{joint}. Equation~\eqref{mean} permits expectation centering when $p\ge1/2$. When $p<1/2$,
\[
 1-p-1/\nu=p(1-2p)/(1+2p)>0 .
\]
Hence \eqref{drift} follows with $d>0$. Along any subsequence where the scale divided by $n^{1-p}$ tends to zero, a positive finite number, or infinity, the mean-centered ratio tends to positive infinity or to a constant. These alternatives exclude a nondegenerate mean-centered limit.

Even allowing new centers, any nondegenerate affine limit must be an affine image of the replacement law. It suffices to consider positive scales, by reflection on any subsequence of negative scales. Indeed choose two continuity probabilities of the limiting quantile functions with distinct finite quantiles for both laws. Such a pair exists by nondegeneracy and monotonicity, taking one sufficiently low and the other sufficiently high. Quantile convergence at this pair determines a finite positive limiting scale ratio and then a finite normalized shift. The replacement law has characteristic function modulus $\exp(-C_0|t|^a)$ with $a=2$ or $\nu$, both different from $\alpha$. No affine change gives index $\alpha$. Sections~\ref{sec:sign} and \ref{sec:mean} establish the remaining assertions.
\end{proof}

\subsection{Spread and tail directions}

For $c\ne0$ the interquartile width divided by $n^\gamma$ tends to $|c|\IQR(Z_\alpha)$. For $c=0$ it is the width divided by $s_n$ that tends to $\IQR(Y)>0$. In the last row at a zero the median minus the mean is asymptotic to $d n^{1-p}$. Indeed the nondegenerate scalar characteristic functions have modulus $\exp(-C_0|t|^a)$ for $a>1$, hence analytic densities by Fourier inversion. Their distribution functions are strictly increasing since a nonzero analytic density cannot vanish on any open interval. Quantile convergence and \eqref{mean} give these conclusions.

For clarity, if a scalar stable exponent has positive and negative radial densities $L_\pm r^{-1-a}$ for $1<a<2$, then its variable $V_0$ satisfies
\[
 \lim_{x\to\infty}x^a\PP(\pm V_0>x)=L_\pm/a .
\]
To see this, cut the compensated integral at radius $\epsilon x$. The smaller part has variance $O((\epsilon x)^{2-a})$, whose Chebyshev cost at $\delta x$ after multiplication by $x^a$ is $O(\epsilon^{2-a}/\delta^2)$. The large compensator is $O((\epsilon x)^{1-a})$, and the probability of multiple larger jumps is $O_\epsilon(x^{-2a})$. Bound by the one-jump probabilities at $(1\pm 2\delta)x$, then let $\epsilon$ and $\delta$ decrease in that order. Thus the leading limit has power-tail constant $|c|^\alpha$ on the side of $c$ and zero on the other. For \eqref{stable} in one coordinate, $L_\pm=\int(\pm J)_+^\nu\dd M$ by radial substitution. In particular at a zero in the last row the power tail is on the left.

\subsection{Which variance is visible?}\label{sec:var}
For one threshold the orders of magnitude are as follows. The final column is the square of the scale of the weak second limit.
\[
\begin{array}{cccc}
 \toprule
 \gamma & \Var B_n & \Var U_n & s_n^2\\
 \midrule
 (1/2,2/3)& n^{2-p}&n& n\\
 2/3 & n^{2-p}& n\log n& n\log n\\
 (2/3,1)& n^{2-p}&n^{2-2p}& n^{2/\nu}\\
 \bottomrule
\end{array}
\]
The first column of variances was proved in \eqref{rawvar} and the integrable case for $U_n$ in Section~\ref{sec:finish}. For $p\le1/2$ put $\cK=\int J^2\dd M$ and define
\[
 j(a,s,b',t)=-\int_0^1 f\big(\max(|y-a|/s,|y-b'|/t)\big)\dd y .
\]
In addition to \eqref{rawvar} we have the following limits for an individual threshold,
\begin{align}
 \frac{\Var U_n}{n\log n}&\longrightarrow\cK &&(p=1/2),\label{critvar}\\
 \frac{\Var U_n}{n^{2-2p}}&\longrightarrow
 \int_{[0,1]^2}\int_{0<s<t<\infty}
 j(a,s,b',t)^2\alpha^2(st)^{-1-\alpha}\dd s\dd t\dd a\dd b'
 &&(p<1/2).\label{pairvar}
\end{align}
Both constants are positive. The quadratic formulas here and in \eqref{rawvar} also give strictly positive limits for every nonzero contrast of distinct thresholds. The variance in \eqref{critvar} is twice the weak Gaussian variance. At a zero $B_n-\E B_n-cS_n$ is simply the centered count with variance \eqref{rawvar}, still different from the clipped residual $U_n$ because $G_W$ retains boundary effects. When $c\ne0$ the raw difference $B_n-\E B_n-cS_n$ has infinite second moment for every $n$, since $S_n$ does while $B_n$ has all moments.

\begin{proof}
For $R\le C_1 n$ and any fixed $C_1$, \eqref{pairerr} at $t=2$ bounds the integrated squared error from using $J_W$ in place of $F_W-G_W$ by
\[
 C n\int_1^{C_1 n}R^{-2p-\epsilon}\dd R .
\]
This is negligible compared with the applicable denominator. To control larger radii, take $C_1\ge\max(1,1/\lambda)$. The new point covers the whole window, $G_W=-nb$, and if any older vertex exists it too covers the window so $F_W=0$. With empty past $F_W$ equals the negative mean Betti number of the younger process. Its difference from $-nb$ is $O(n^{1-p}+nR^{-p})$ by \eqref{tile} and restoring ages above radius $R$ at cost at most $C n\int_{r>R} r\dd v$ using the neighbor bound. The probability of any older vertex is at most $nR^{-\alpha}$. Also $\E J_W^2\le C n^3R^{-\alpha}$ by $|K_W|\le Cn$. Thus the tail error is bounded by
\[
 C n^{3-\alpha-2p} C_1^{-\alpha}
       +C n^{4-2\alpha}C_1^{-2\alpha}.
\]
Letting $C_1\to\infty$ proves that $\E|U_n-Q_n|^2$ is little-oh of the stated denominator.

For $p<1/2$ rescale both centers and radii in the isometry for $Q_n$ by $n$. This gives \eqref{pairvar} with lower cutoff $s\ge1/n$. The contribution below $s=\epsilon$ in the extended integral is $O(\epsilon^{2-\nu})$ by \eqref{far} and \eqref{pairmeasure} in unit length. At large sizes use boundedness of $j$ and both centers restricted to $[0,1]$. When both sizes exceed $1/\lambda$ we have $j=b$. At $p=1/2$ the range $R>n$ costs $O(n)$ by the $n^3R^{-\alpha}$ bound. For $1\le R\le n$ put $R=n^\theta$, $x=na$ in \eqref{pairmeasure}. After division by $n\log n$ the integral on this band is exactly
\[
 \int_0^1\int_0^1\int
 \one_{\{na+n^\theta z_0\in W\}}(K_W/n^\theta)^2
                    \dd M\dd a\dd\theta ,
\]
where the two radii are $n^\theta,wn^\theta$. By \eqref{far} dominated convergence over $0<\theta<1$ yields the full logarithmic constant. The band $1/2<\theta<1$ carries half of it and was discarded in first mean for weak convergence. Nondegeneracy at criticality follows from \eqref{inverse}.

For a contrast, a zero in \eqref{pairvar} would force the corresponding continuous combination of $j$ to vanish everywhere for $0<s<t$, including at $a=b'=0$. There $j(0,s,0,t)=-g(0,s)$. A zero in \eqref{rawvar} likewise forces the combination of $g(0,s)$ to vanish for every $s>0$. But $g(0,s)/s=\int_0^{1/s}f(v)\dd v$, so differentiation would give a zero combination of the profiles. The distinct plateau endpoints rule this out as in \eqref{inverse}.
\end{proof}

\section{Observing and calibrating the second law}\label{sec:observe}

\subsection{Three windows without marks}

Use two distinct fixed thresholds and three disjoint intervals of equal length $l$. In each interval take the two induced graphs on the same vertices. Write $B^{(j)}\in\R^2$, $j=0,1,2$, for their vectors of loop counts. Having the graphs and interval assignments suffices. Put
\begin{equation}\label{transverse}
 X=B^{(1)}-B^{(0)},\quad Y'=B^{(2)}-B^{(0)},\qquad
 Q(l)=\frac{|\det(X,Y')|}{(\norm X^2+\norm{Y'}^2)^{1/2}},
\end{equation}
with value zero if the denominator vanishes. In this formula $\norm X$ denotes the Euclidean norm.

\begin{proposition}\label{prop:observe}
The ratio $Q(l)/s_l$ converges in law to a finite, strictly positive random variable. This holds also if both entries of $\mathbf c$ vanish. One triple suffices for pointwise consistent classification of the three regimes as its length increases. Two triples of different lengths also give separate estimates of the power and logarithmic exponents.
\end{proposition}
\begin{proof}
If the two columns $X,Y'$ have singular values $\sigma_1\ge\sigma_2$, then $Q$ lies between $\sigma_2/\sqrt2$ and $\sigma_2$, since the numerator is $\sigma_1\sigma_2$ and the denominator is $(\sigma_1^2+\sigma_2^2)^{1/2}$. The observations are independent across windows because the complexes are induced separately. Write each vector exactly as $l\mathbf b+l^\gamma\mathbf c Z_{j,l}+s_l V_{j,l}$ using the two coordinates on the left in \eqref{joint}. Denote their independent limiting copies by $(Z_j,V_j)$, and put
\[
 a=Z_1-Z_0,\quad b'=Z_2-Z_0,\quad U=V_1-V_0,\quad V'=V_2-V_0 .
\]
The determinant term of order $l^{2\gamma}$ vanishes identically. Since $s_l/l^\gamma\to0$, for $\mathbf c\ne0$ the limit of the ratio is
\[
 \frac{|\det(\mathbf c,aV'-b'U)|}
      {\norm{\mathbf c}\sqrt{a^2+(b')^2}} .
\]
The denominator is nonzero almost surely by the continuous stable law. Conditional on $a,b'$ at least one of $V_1,V_2$ has nonzero coefficient and an independent density, proving positivity. For $\mathbf c=0$ the limit is \eqref{transverse} with $U,V'$ in place of $X,Y'$. Conditional on $V_0$ these differences have a joint density. This proves the first assertion.

Write $s_l=l^{a_s}(\log l)^{b_s}$ and $T(l)=\log(1\vee Q(l))$. Then
$T(l)=a_s\log l+b_s\log\log l+\Op(1)$.
In particular the single statistic
\[
  \frac{T(l)-\tfrac12\log l}{\log\log l}
\]
converges in probability to $0$, $1/2$ or $+\infty$ in the three successive rows. Classify using cuts $1/4$ and $3/4$. This uses the known list of alternatives.

To estimate both exponents, compare the general subsample rate estimation principle in \cite{MP}. Use triples of lengths $n$ and $n^2$ in a sample of length $3n+3n^2$, and set
\[
 \widehat a=\frac{T(n^2)-T(n)}{\log n},\qquad
 \widehat b=\frac{2T(n)-T(n^2)}{\log\log n}.
\]
Since $\log\log(n^2)=\log\log n+\log2$, the errors are respectively $\Op(1/\log n)$ and $\Op(1/\log\log n)$. The exponent pairs in increasing order of $\gamma$ are $(1/2,0),(1/2,1/2),(\gamma/(2-\gamma),0)$. Select the last row if $\widehat a>1/2+1/\sqrt{\log n}$. Otherwise select the middle row if $\widehat b>1/4$ and the first row in the remaining case. The rates prove consistency. In the last row $2\widehat a/(1+\widehat a)$ consistently estimates $\gamma$.

For almost sure classification take $n=2^j$ with $2j+1$ independent triples at each length at stage $j$ and use the two sample medians of $T$. A fixed bounded interval about $\log s_l$ contains $T(l)$ with probability at least $3/4$ for large $l$. The chance of median failure is exponentially small in $j$ by the binomial bound. Borel--Cantelli gives eventual correct classification even without independence across stages.
\end{proof}

These procedures do not distinguish individual exponents $\gamma$ within the lower Gaussian row. They assert no uniform accuracy near a moving transition. A table of two total counts for the entire sample does not supply the separate induced observations.

\subsection{Using the marked positions}

There are two different precision requirements. To learn the second law from smaller intervals, a slope fitted on two large intervals suffices. To subtract the first response on the original interval, we give a more accurate estimator using insertions. Neither construction needs population values of $b,c,d$.

\begin{proposition}[Calibration on larger windows]\label{prop:sub}
Suppose $\gamma$ is known and window membership, the induced counts and the sums of $u^{-\gamma}$ in the required windows are observed at a fixed finite list of thresholds. The empirical distribution of the following estimated residuals converges weakly in probability to $\Law(\mathbf Y)$. Its characteristic function converges in probability uniformly on every compact set.
\end{proposition}
\begin{proof}
Use two disjoint intervals of length $L=\lfloor n/4\rfloor$ to compute
\[
 \widetilde{\mathbf c}=\frac{\mathbf B_1-\mathbf B_2}{S_1-S_2},
 \qquad
 \widetilde{\mathbf b}=\frac{\mathbf B_1-\widetilde{\mathbf c}S_1}{L},
\]
setting the slope to zero if necessary. Quantities with subscripts $1,2$ refer to these intervals. Put $V_i=(\mathbf B_i-L\mathbf b-\mathbf c S_i)/s_L$. The probability of a zero denominator tends to zero, since $(S_1-S_2)/L^\gamma$ has a continuous nondegenerate limit. By \eqref{joint},
\[
 \frac{L^\gamma}{s_L}(\widetilde{\mathbf c}-\mathbf c)
 \ \Rightarrow\ \frac{\mathbf Y_1-\mathbf Y_2}{Z_1-Z_2},
 \qquad
 L(\widetilde{\mathbf b}-\mathbf b)=s_L V_1-
                    (\widetilde{\mathbf c}-\mathbf c)S_1=\Op(s_L)
\]
for independent copies of the limiting pair. Thus the slope error at the original scale need not be negligible.

In the remaining sample take all disjoint full blocks of a partition of length $m=\lfloor\sqrt n\rfloor$. For each such block $I$ form
\[
 \widetilde V_I=
 \frac{\mathbf B_I-m\widetilde{\mathbf b}-\widetilde{\mathbf c}S_I}{s_m}.
\]
This is a subsampling argument in the spirit of \cite[Section 2]{PRW}. On a typical block, using $S_I=\Op(m^\gamma)$, replacement of the true coefficients costs
\[
 \Op\left(\frac{m s_L}{L s_m}+
           \frac{m^\gamma s_L}{L^\gamma s_m}\right)=\op(1).
\]
Indeed the power in $s_n$ is strictly below $\gamma<1$, and the logarithm at $\gamma=2/3$ does not offset either saving. For each bounded Lipschitz function the mean absolute change of its value tends to zero by boundedness. This remains true on averaging over blocks despite the common estimates. With true coefficients the blocks are independent with common law tending to $\Law(\mathbf Y)$, and their number tends to infinity. The variance bound for bounded tests gives convergence in probability. This gives weak convergence in probability, for example by using a countable convergence-determining class and the subsequence criterion.

For frequencies of norm at most $H$, the uniform change per block is at most $\min(2,H\norm{\widetilde V_I-V_I})$, where $V_I$ uses true coefficients. Its expectation tends to zero. For the true residuals take a finite frequency net. On $\norm{V_I}\le K$ the exponentials are $K$-Lipschitz in frequency and the expected empirical fraction outside is arbitrarily small for large $K$ by tightness. This proves the asserted uniform convergence, retaining the phase.
\end{proof}

For the next construction suppose the positions, marks, $\gamma$ and the edge rule are known. In this case the first response can be removed at the full observation length.

\begin{proposition}\label{prop:cal}
For any fixed finite threshold list there are estimates from one marked interval with
\begin{equation}\label{est}
 \max_i\norm{\widehat c_i-c_i}_2=o(n^{-\Delta}),\qquad
 \Delta=\gamma-\max(1/2,1/\nu)>0 .
\end{equation}
One may replace $\mathbf c$ by $\widehat{\mathbf c}$ in \eqref{joint}. From the same observation model one can consistently estimate the characteristic function of $\mathbf Y$ uniformly on each compact frequency set, including its phase.
\end{proposition}
\begin{proof}
Choose $\Delta/(1-\gamma)<t$ and $t+p\Delta<l<1-2\Delta$. Such a choice exists since $\Delta\le\gamma(1-\gamma)/(2-\gamma)$ and
\[
 \frac{\gamma(1-\gamma)}{2-\gamma}
 \left(\frac1{1-\gamma}+p+2\right)=1-\frac{(1-\gamma)^2}{2-\gamma}<1 .
\]
Partition into disjoint full blocks of length $n^l$, discarding the remainder. In each retain marks above $u=R^{-\alpha}$ for $R=n^t$, and measure the change upon inserting the midpoint at mark $u$. Average the changes divided by $R$ to estimate $c_i$. The block mean is $F_W(z,\varnothing)/R$ with $W$ now that block. Equations \eqref{empty} and \eqref{decay} bound the bias by
\[
 C\big(R^{\gamma-1}+(R/n^l)^{1/p}\big)=o(n^{-\Delta}) .
\]
The second moments per block are bounded by \eqref{capmom}, whose face majorant still applies after deleting older marks. Independence bounds the standard deviation by $O(n^{(l-1)/2})$. This proves \eqref{est}. Tightness of $S_n/n^\gamma$ gives $(\widehat{\mathbf c}-\mathbf c)S_n/s_n\to0$ in probability, with no independence assumption on the estimator.

An estimated contrast should be applied to centered counts. Equation~\eqref{est} alone does not control an error multiplied by $n\mathbf b$. For a contrast without density centering, take differences between the count vectors in two induced halves of length $m=n/2$. Apply weights $(\widehat c_j,-\widehat c_i)$ to coordinates $i,j$ when the true weight vector is nonzero, and divide by $s_m$. The limit is the true contrast of two independent residual copies differenced. Indeed the means cancel, the true contrast annihilates the first driver, and the unweighted difference is $\Op(m^\gamma)$. For $\mathbf c\ne0$ one may likewise project onto $\widehat{\mathbf c}^{\perp}$, defining the projection arbitrarily as a bounded operator at zero. The projection error near $\mathbf c$ is $O(\norm{\widehat{\mathbf c}-\mathbf c})$ by its matrix formula. The limit has full dimension in $\mathbf c^\perp$. These differences symmetrize the law.

Here is another way to retain skewness with no separate calibration sample. It uses only stable scaling and addition (compare \cite[Properties 1--2]{MK}) once the block estimates are available. Set $m=\lfloor\sqrt n\rfloor$ and use $\lfloor n/(3m)\rfloor$ disjoint triples of length-$m$ intervals. In each interval $I$ compute the estimator at length $m$ using only that interval. Put
\[
 Y_I=\mathbf B_I-\widehat{\mathbf c}_I S_I,\qquad
 D=\frac{2Y_{I_1}-Y_{I_2}-Y_{I_3}}{s_m}.
\]
Independence within each row of triples and \eqref{joint} give a common triple law tending to that of $2\mathbf Y_1-\mathbf Y_2-\mathbf Y_3$ for independent copies. The constant $m\mathbf b$ cancels. Let $\Psi$ be the continuous log characteristic function of $\mathbf Y$, zero at the origin, and $\lambda_*=2$ in the Gaussian rows or $\nu$ in the stable row. Positive homogeneity gives the limiting triple exponent
\begin{equation}\label{logcf}
 \Lambda(\xi)=(2^{\lambda_*}+2)\Re\Psi(\xi)
                  +i(2^{\lambda_*}-2)\Im\Psi(\xi).
\end{equation}

The empirical characteristic function of the triples converges uniformly in probability on each fixed closed ball to $\exp\Lambda$. On any finite net this follows by the bounded variance of each test and convergence of expectations. Tightness of the triple laws makes the expected empirical fraction with $\norm D>K$ arbitrarily small for large $K$. On the rest the tests are $K$-Lipschitz, proving the uniform assertion by net refinement. The limiting modulus has a positive minimum on the ball. With probability tending to one a continuous log of the empirical function exists there with value zero at zero. Use this branch, with arbitrary fallback on failure. Uniform convergence of the logs follows by taking the principal log of the ratio to the limiting function in a disk around one. Divide the real and imaginary parts by the respective positive factors in \eqref{logcf} and exponentiate. This proves the claim on any compact subset of the ball. The finite-sample estimate need not itself be positive definite.
\end{proof}

\subsection{Edge counts as a control}\label{sec:edge}

There is a way to realize cancellation at every threshold if population weights are available. Write $E_n(\beta)$ for the induced edge count. Its first profile is $A$, with
\begin{equation}\label{edges}
 b_E=\frac{\beta}{1-\gamma},\qquad c_E=\frac{\beta}{\gamma},\qquad
 d_E=\frac{2\lambda^\alpha}{p(1-p)^2}.
\end{equation}
Indeed \eqref{older} counts each edge at its younger endpoint and the two integrals in \eqref{profile} give the other constants. The predictable increment is the number of true older neighbors plus $\int_W(a_z(y)-u)_+\dd y$. Its difference from $\int_W a_z(y)\dd y$ has uniformly bounded second norm since the older count has bounded second moment and $R\int\min(A,u)=O(1)$. The empty-past bound and cut bounds therefore give \eqref{mean} for edges by the proof of Lemma~\ref{lem:ends}. The clipped edge residual has second norm $O(\sqrt n)$, with joint Gaussian convergence in the integrable row by the very same block comparison, since the older count stabilizes and the subtracted integral difference has a full-line limit. Its contribution on the other two scales vanishes.

For $C_n=B_n-(c/c_E)E_n(\beta)$ the effective profile $\tilde f=f-(c/c_E)A$ has zero integral. By Lemma~\ref{lem:dens} the ratio $\tilde f/A$ is nondecreasing on $[0,\infty)$ and strictly increasing beyond $\lambda$. The zero integral implies strict negative and positive parts in that order. Subtracting the $p$th power of a separating radius from $|t|^p$ in the weighted integral proves $d-(c/c_E)d_E>0$. Consequently $C_n$ exhibits the drift \eqref{drift} for $\gamma>2/3$ with this new coefficient, and at and above $2/3$ its density-centered limit is the original Betti second law. The pair weight for edges at these scales is zero, so its subtraction changes no pair signs.

With edges at two different thresholds one can cancel both $c$ and $d$ using the unique solution of the two linear equations from \eqref{edges}, since the two rows scale as $\beta$ and $\beta^\alpha$. The resulting expectation-centered contrast has the second law without the shift. In the lower Gaussian row both constructions have positive variance by the protected square proof, as edge counts add only degree-two terms in the indicators. All statements here use induced edge counts.

\subsection{Why fitting face counts leaves a fluctuation}\label{sec:cliques}

Even exact face counts leave a rank undetermined. Write $F_i$ for the numbers of $i$-faces. Then $B_n=F_1-F_0+\dim H_0-\rk\partial_2$. For instance, at $\beta=2$, $\gamma=3/4$ consider two disjoint unions.
\begin{itemize}
\item An octahedron boundary, a chordless square and two single edges.
\item Two paths on six vertices with the distance-two edges added, and two isolated vertices.
\end{itemize}
Both have $(F_0,F_1,F_2)=(14,18,8)$, no higher faces and four components. Their first Betti numbers are one and zero. In the second example the triangles can be removed successively from an end by collapsing the end vertex to its neighbor.

Here are strict realizations. The paths use mark $4/5$ and spacing $1/2$. For the octahedron take $a=2$, $b'=5/4$, $\epsilon=10^{-4}$ and $t_i=i/20$, $i=0,1,2$. Use left and right vertices at
\[
 -\big(ab'/2+b't_i-t_i^2/2+\epsilon\big),
 \qquad ab'/2-at_i-t_i^2/2 ,
\]
respectively with marks $(a+t_i)^{-4/3}$ and $(b'-t_i)^{-4}$. Each side is a clique and the left marks are older. The cross threshold minus distance for $i,j$ is $(t_i-t_j)^2/2-\epsilon$. Thus precisely a matching is missing. Use the earlier square, separate components sufficiently and perturb into small open boxes. Such configurations have positive probability on a sufficiently large interval. This finite ambiguity motivates a separate question about asymptotic linear prediction.

Let $C_{m,n}(\beta')$ count unordered $m$-vertex cliques in the induced interval at threshold $\beta'>0$ on the same process with the same $\gamma$. Write $\xi_j(\beta')$ for their mean density at size $j$, with $\xi_1=1$. Each is finite by the youngest-vertex bound and positive by placing $j$ points close together. A subscript $\beta'$ on $A$ means to use $\lambda'=\beta'/2$.

\begin{proposition}\label{prop:cliques}
Fix one loop statistic $B_n$ at $\beta$. Let
\[
 D_n^*=B_n-\sum_{i=1}^k t_i C_{m_i,n}(\beta_i')
\]
with any finite list of fixed real weights, positive thresholds and positive integer sizes. With $b^*,c^*$ the corresponding linear combinations of densities and first coefficients,
\[
 \frac{D_n^*-nb^*-c^*S_n}{s_n}
\]
converges jointly with $S_n/n^\gamma$ to a pair of independent nondegenerate variables. In particular no such fit and deterministic recentering can make the discrepancy $o_{\PP}(s_n)$, even if $c^*=0$.
\end{proposition}
\begin{proof}
The vertex count has density one, coefficient zero and only its ordinary centered Poisson fluctuation on scale $\sqrt n$. For $m\ge2$ the first profile and coefficient are
\[
 f_{m,\beta'}=\xi_{m-1}(\beta') A_{\beta'},\qquad
 c_{m,\beta'}=\xi_{m-1}(\beta')\beta'/\gamma .
\]
The pair profile for $m=2$ is zero. For $m\ge3$ it is
\begin{equation}\label{cliquepair}
 J_{m,\beta'}(w,z_0)=
 +\xi_{m-2}(\beta')\int_\R A_{\beta'}\big(\max(|t|,|t-z_0|/w)\big)\dd t .
\end{equation}
The plus sign counts common completions. We verify the joint approximation since a leading stable limit for each count separately would not suffice.

At a constant cap $a$, the expected number of $j$-cliques in length $L\ge1$ is $La\xi_j+O(L^{1-p})$. Tiling with \eqref{cut} gives the density and the uniform error, and rescaling gives the factor $a$. The varying-cap estimate \eqref{freeze} holds with $h(a)$ replaced by $a\xi_j$ by the same youngest-mark charge. In particular the cliques containing the insertion alone use $j=m-1$. In the presence of one specified adjacent older point, the additional cliques containing both use $j=m-2$ below the minimum cap, for $m\ge3$. This gives the finite pair weight
\[
 K_{m,W}=\xi_{m-2}\int_W\min(a_z(y),a_{z'}(y))\dd y
\]
at this threshold. The additional single edge when $m=2$ was bounded in Section~\ref{sec:edge}. For the vertex count the clipped profile is identically zero.

In detail, count only faces containing $z$ in \eqref{shared}. Crossing younger faces have exactly the same charge bound, with the fixed number of completions appropriate to $m$. A face counted in more than one piece has only specified vertices, with at most $(1+k)^m$ choices per piece for $k$ older points. In \eqref{delete} the affected faces with a random vertex can still be charged below the cap of the deleted specified vertex or below that of $z$. Thus \eqref{farS} and the completion cost \eqref{complete} are unchanged. On the completed background the two clique counts just described are exact, and the variation of the minimum is bounded by the sum of the variations. The direct bound on each is $C m_S$ since both require the cap of $z$. This proves the empty and single-older-point bounds \eqref{empty} and \eqref{oneold} with the new weights. The absolute majorant \eqref{far} applies to \eqref{cliquepair} and $K_{m,W}/R$. Hence the deletion, near-count and compensation bounds through \eqref{pairerr} apply verbatim. In the integrable case stabilization at a fixed mark follows once the finite link is in the window. The mean comparison by reverse restoration and the passage from \eqref{identity} to \eqref{transfer} use only these estimates and the first profile. Thus the joint block and ordered pair arguments give a limit for the displayed discrepancy, using common noise as in \eqref{joint}.

For $p\le1/2$, degeneracy would force $J=\sum_{i:m_i\ge3} t_i J_{m_i,\beta_i'}$ almost everywhere by the variance or real characteristic exponent. The identity extends by continuity to $w=1$. Differentiate in $z_0=2t>0$ as in \eqref{inverse}. This expresses $f(t)$ as a linear combination of the $A_{\beta_i'}(t)$, with multipliers $-t_i\xi_{m_i-2}(\beta_i')$. Beyond all plateau endpoints every cap is proportional to $t^{-1/(1-\gamma)}$. It follows that $h(a)/a$ would be constant for all sufficiently small $a>0$, contradicting Lemma~\ref{lem:dens}.

For $p>1/2$ modify the protected squares of Section~\ref{sec:finish}. Protect at the largest threshold in use and choose the strict square at $\beta$. Subdivide each of its four boxes into $r$ smaller disjoint boxes with $4r>\max(1,m_1,\ldots,m_k)$, taking the original boxes small enough that each group is a clique at $\beta$. On the Bernoulli event with at most one point per small box, write $I_{ab}$ for their occupancies. The Betti contribution is exactly
\[
 \prod_{a=1}^4\left(1-\prod_{b=1}^r(1-I_{ab})\right).
\]
Indeed one can collapse each occupied group to one vertex. The map sending the group to its representative and fixing the other vertices carries every simplex together with its image into a simplex, so linear interpolation gives a homotopy to the identity. The remaining graph is an induced subgraph of the square. In contrast, after pre-sampling locations each clique count is a polynomial of degree at most its size in these same indicators, whatever its threshold. The top centered product of degree $4r$ has coefficient of absolute value one in the discrepancy even after subtracting the deterministic point integral. Its conditional variance gives the same positive linear bound for the clipped residual as before. This proves nondegeneracy in the Gaussian block limit.

Finally, if $c^*\ne0$, the leading nondegenerate law on scale $n^\gamma$ precludes concentration on any smaller scale by deterministic translation. When $c^*=0$ use the just-proved second law. In either case two separated limiting quantiles suffice.
\end{proof}

The proposition concerns fixed linear combinations. It makes no assertion about nonlinear predictors or collections of counts growing with the window.

\subsection{What point scores cannot remove}\label{sec:necessity}

For $p\le1/2$ no deterministic constant and additive sum of individual point scores, even depending on $n$, can make $B_n$ tight on scale $\sqrt n$ after subtraction. To prove this take four independent half-intensity processes $A_1,A_2,B_1',B_2'$ and evaluate the statistic on $A_i+B_j'$ for $i,j=1,2$. The alternating sum with signs $(-1)^{i+j}$ cancels every such correction. It also cancels the mean and the deterministic one-point integral in \eqref{U}. By \eqref{approx} it equals the alternating sum of $Q_n$ up to $\op(s_n)$. The remaining integral counts only cross pairs between an $A$ and a $B'$ with the indicated signs. All deterministic compensators and terms linear in the input cancel, since the half intensities agree.

More explicitly superpose the four processes, retaining independent uniform labels. The ordered compensated pair kernel is $K_W$ times the signed cross-pair indicator, zero for same-family pairs. Its first projections vanish by the label average. The proof of Lemma~\ref{lem:tuple} applies with labeled points, multiplying the shape measure by four and averaging the two independent labels since the total intensity is doubled. The absolute and squared bounds are unchanged up to constants. The signed multiplier is nonzero with probability $1/2$, so the limit on scale $s_n$ is nondegenerate by \eqref{inverse}. Tightness of each corrected statistic on scale $\sqrt n=o(s_n)$ would force the alternating sum divided by $s_n$ to tend to zero. This is a contradiction.

At $p=1/2$ the explicit pair subtraction leaves a smaller Gaussian limit. In fact
\[
 (S_n/n^\gamma,\ Q_n/\sqrt{n\log n},\ (U_n-Q_n)/\sqrt n)
\]
converges to three independent variables, the first two as in Theorem~\ref{th:joint} and the last centered normal with variance
\[
 \int_0^1\E\big|F_\infty(0,u)-cR-J_\infty(0,u)\big|^2\dd u>0 .
\]
Here $J_\infty$ uses the full-line weight $RJ$ over all older points. For fixed $u$ its $L^2$ existence and the convergence from $J_W$ follow by \eqref{far} and isometry. Estimate \eqref{pairerr} gives an integrable envelope for the corrected integrand. The block proof of \eqref{integrable} applies verbatim with this integrand, and the protected product of four indicators still has positive variance after subtracting a quadratic polynomial. For independence, approximate the last coordinate by fixed blocks and then condition each on radii bounded by a fixed $H$. The per-block error tends to zero in second mean as $H\to\infty$. Remove radii below $H$ from the critical pair minimum at variance cost $O_H(n)$, and use the upper and shape cutoffs already proved. The three retained radius sets are disjoint for large $n$. Passing through the cutoffs proves the assertion. With $B_n-\E B_n-cS_n-Q_n$ in the last coordinate the limit has an additional shift $d$ by \eqref{identity} and \eqref{tail}.

\section{Nonlinear random grains at fixed intensity}\label{sec:grain}

\subsection{A coverage representation of the graph pair}

The graph calculation admits a direct comparison with a nonlinear coverage field. Continue the Poisson process independently to the full line outside $W$ and define, for $0<a\le1$,
\[
 X_a(y)=\#\{(x,u)\in\Pi: |y-x|\le\lambda u^{-\gamma}a^{\gamma-1}\},
 \qquad m_a=\E X_a(y)=\frac{\beta}{1-\gamma}a^{\gamma-1}.
\]
These auxiliary intervals describe cap level sets. The true older-neighbor geometry was accounted for in Section~\ref{sec:cond}. Put $P_2(v,m)=(v-m)^2-v$. For $p\le1/2$,
\begin{equation}\label{bridge}
 \E\left|U_n+\frac12\int_0^1h'(a)\int_W P_2(X_a(y),m_a)\dd y\dd a\right|
 =o(s_n).
\end{equation}

To verify this, first restrict centers to $W$ and replace $m_a$ by the corresponding restricted mean at $y$. The negative half integral then equals $Q_n$ exactly. Indeed the factorial expansion of $P_2$ is the compensated sum over both orderings of distinct covering pairs. Since $h$ is Lipschitz and $h(0)=0$, integrating $h'$ against the two level indicators gives $h$ at the smaller cap. The bound $\int_0^1m_a^2\dd a<\infty$ justifies Fubini even for the individual absolute factorial terms.

For the unrestricted centers the ordered kernel is
\[
 R\int_\R\one_W(x+Rt)k_\omega(t)\dd t,\qquad
 k_\omega(t)=-f(\max(|t|,|t-z_0|/w)).
\]
Put $\bar k_\omega=\int|k_\omega|$, bounded by \eqref{far}. Its weight has $L^1(dx)$ norm at most $nR\bar k_\omega$ and $L^2(dx)$ norm at most $\sqrt n R\bar k_\omega$ by Minkowski. These bounds work also for the restricted kernel. Thus \eqref{split} and the critical upper truncation apply to both. On the retained radii, up to $H n^{1/\nu}$ or $\sqrt n$, the $L^2(dx)$ norm of the difference of the two spatial indicators
\[
 \one_W(x+Rt),\qquad
 \one_W(x+Rt)\one_W(x)\one_W(x+Rz_0)
\]
divided by $\sqrt n$ is at most $C\min(1,\sqrt{R(|t|+|z_0|)/n})$. It tends to zero uniformly in those radii for fixed $t,\omega$. Minkowski and dominated convergence first in $t$ and then against $M$ using $\bar k_\omega^2$ give a squared isometry error $o(s_n^2)$ on the retained range, since $n\int_1^{H n^{1/\nu}} R^{1-\nu}\dd R=O_H(s_n^2)$ for $\nu<2$, with the logarithmic counterpart at equality. Removing cutoffs and using \eqref{approx} proves \eqref{bridge}. With $B_n-nb-cS_n$ in place of $U_n$ the conclusion after division by $s_n$ is convergence in probability by \eqref{transfer}. The coverage fields for different $a$ in this identity all use the same points.

\subsection{The fixed-intensity classification}

We now use a separate Poisson model. The letters $\alpha\in(1,2)$ and $p=\alpha-1$ describe its size tail, with no graph parameter required. Fix $D\ge1$ and a bounded Borel set $K\subset\R^D$ of positive volume. Take Poisson intensity $dx\,l(r)\dd r$ on $\R^D\times(0,\infty)$ where $l\ge0$, $0<\int l<\infty$ is fixed and $l(r)\sim c_l r^{-1-\alpha}$ as $r\to\infty$, $c_l>0$. Equivalently the sizes have density $l/\int l$ and the spatial intensity is $\int l$. A point $(x,r)$ covers $x+r^{1/D}K$. Write $X(y)$ for the number covering $y$, $\mu=|K|\int_0^\infty r l(r)\dd r$, and
\begin{equation}\label{covgr}
 C_X(h)=\Cov(X(0),X(h))=\int_0^\infty
 |r^{1/D}K\cap(h+r^{1/D}K)|l(r)\dd r.
\end{equation}
In this section $n$ is the volume scaling factor. We allow sets with irregular boundary and tests of either sign.

For $N\sim\Pois(\mu)$ use the monic Charlier polynomials and coefficients
\begin{align}
 e^{-\mu z}(1+z)^v&=\sum_{j\ge0}P_j(v,\mu)z^j/j!,&
 d_j&=\mu^{-j}\E[G(N)P_j(N,\mu)] .\label{charlier}
\end{align}
Assume $G$ is real, nonconstant in $L^2(\Law(N))$, with first nonzero coefficient of positive order $q$. For real $\phi\in L^1\cap L^\infty(\R^D)$ let
\[
 T_n(G,\phi)=\int_{\R^D}\phi(y/n^{1/D})\{G(X(y))-\E G(N)\}\dd y .
\]
With the shape measure and $\nu_j=1+jp$ of Section~\ref{sec:tuple}, write
\[
 A_j(\omega)=\left|K\cap\bigcap_{i=2}^j(z_i+w_i^{1/D}K)\right|,
 \quad A_1=|K|,\qquad
 \cK_j=\int A_j^2\dd M_j .
\]

\begin{theorem}[Fixed-intensity grain limits]\label{th:grain}
For every finite list of tests the following limits hold jointly.
\begin{enumerate}
\item If $qp<1$, $T_n(G,\phi)/n^{1/\nu_q}$ tends to a centered independently scattered $\nu_q$-stable integral. Its log characteristic function at $\theta$ is
\begin{equation}\label{grainstable}
 \int_{\R^D} da\int dM_q\int_0^\infty
 \big(e^{i\theta d_q\phi(a) A_q \rho}-1-i\theta d_q\phi(a) A_q\rho\big)
                     \rho^{-1-\nu_q}\dd\rho .
\end{equation}
\item If $qp=1$, $T_n(G,\phi)/\sqrt{n\log n}$ tends to centered Gaussian white noise tested against $\phi$, with variance density $d_q^2\cK_q/2$.
\item If $qp>1$, $T_n(G,\phi)/\sqrt n$ tends to centered Gaussian white noise with variance density
\begin{equation}\label{grainshort}
 \sum_{j\ge q}\frac{d_j^2}{j!}\int_{\R^D} C_X(h)^j\dd h .
\end{equation}
\end{enumerate}
A white noise of variance density $v$ has covariance $v\int\phi\psi$ on tests $\phi,\psi$. The limits are nondegenerate for nonzero tests. For finitely many functions $G$ on the same process, use the same limiting random measure for the same order, and independent random measures at distinct orders. In the last row take the sum in second mean. In particular two functions in that row with coefficients $d_j,d'_j$ have limiting cross-covariance
\[
 \left(\int\phi\psi\right)\sum_{jp>1}
      \frac{d_jd'_j}{j!}\int_{\R^D}C_X(h)^j\dd h ,
\]
which need not vanish even for different first nonzero orders.
\end{theorem}

For the linear problem see Kaj, Leskel\"a, Norros and Schmidt \cite{Kaj} and Surgailis \cite[Theorem 1]{Sur}. For one-dimensional interval grains, move the centers to the left endpoints by a translation depending on size. This preserves the product intensity. The bounded instantaneous observables of the resulting infinite-source stream with unit session weights lie in the setting of Roueff, Samorodnitsky and Soulier \cite[Remark 1 and Theorem 5]{RSS}. For an interval test their leading response to one session is $\E[G(N+1)-G(N)]$. This is $d_1$ by the Poisson identity and vanishes in the canceled case.

Surgailis \cite[Proposition 2]{Sur} gives the fixed-intensity first-order reduction. With \eqref{charlier} the first multiplier is $\E[G(N)(N-\mu)]/\mu$, equal to one for $G(v)=v$. We use the normalization of \cite[(4.7)]{Sur} at intensity one throughout, including the division by $\mu$ absent from the expression just after (4.13) in the cited preprint. The vanishing criterion is unchanged. Bierm\'e, Durieu and Surgailis \cite[Theorem 1 and Remark 1]{BDS} obtain a common stable driver for fixed excursion levels $k\ge1$, with multipliers $e^{-\mu}\mu^{k-1}/(k-1)!$, under hypotheses permitting more general grain geometry. Thus cancellation for a linear combination of these levels is already visible at first order. Their Theorem 2 uses finite second volume moment and a finite-range approximation. Here finite-range approximation still works when the relevant covariance \emph{power} is integrable.

Theorem~\ref{th:grain} gives the nondegenerate law for the fixed-intensity part of \cite[Remark 5]{Sur} under the stated density and shape hypotheses. For $q\ge2$ with $qp\le1$ we need the actual distribution of the intersections, including their compensation. A variance estimate alone would miss the scale when $qp<1$ and the weak variance when $qp=1$.

\subsection{Proof of Theorem~\ref{th:grain}}

Multiplying two generating functions and averaging at $N$ gives $e^{\mu z z'}$, so the squared norm of $P_j$ is $j!\mu^j$. If a square-integrable function is orthogonal to all polynomials, its expectation against the generating function is identically zero by analyticity, justified on every compact set by Cauchy--Schwarz and Poisson exponential moments. Expanding in $1+z$ proves the function vanishes. Hence
\[
 G(N)-\E G(N)=\sum_{j\ge q}\frac{d_j}{j!}P_j(N,\mu),\qquad
 \sum_{j\ge q} d_j^2\mu^j/j!=\Var G(N).
\]
For a count on a set of intensity $\mu$, the coefficient at order $j$ in \eqref{charlier}, multiplied by $j!$, is the sum of the falling factorials of order $i$ times $\binom ji(-\mu)^{j-i}$, $0\le i\le j$. This is the fully compensated integral of the product of $j$ set indicators on distinct points. Permutation symmetry cancels the factorial when ordering by size. Thus
\begin{equation}\label{grainchaos}
 T_n(G,\phi)=\sum_{j\ge q}d_j I_j(K_{n,j}),\qquad
 K_{n,j}=\int_{\R^D}\phi(y/n^{1/D})\prod_{i=1}^j
                 \one_{\{y\in x_i+r_i^{1/D}K\}}\dd y .
\end{equation}
The expansion integrates in $L^2$ by $\phi\in L^1$ and stationarity. Fubini for fixed terms follows from the absolute factorial expansion or \eqref{iso}. The covariance of the order-$j$ field $P_j/j!$ between two locations is $C_X(h)^j/j!$, by integrating common covers and ordering, equivalently by the joint generating function.

\paragraph{Summable orders.}
Bounded diameter and the first moment tail give
\begin{equation}\label{covbound}
 0\le C_X(h)\le\mu,\qquad C_X(h)\le C(1+|h|)^{-Dp}.
\end{equation}
Indeed grains covering two points must have $r\ge c|h|^D$, and the center volume is at most $r|K|$. For any $j_0p>1$ the sum over $j\ge j_0$ in \eqref{grainchaos} has variance at most
\begin{equation}\label{graintail}
 n\norm{\phi}_2^2 \Var(G(N))\int_{\R^D}(C_X(h)/\mu)^{j_0}\dd h .
\end{equation}
This follows by translation Cauchy--Schwarz and orthogonality. It is $O(n)$ and divided by $n$ tends to zero as $j_0\to\infty$ since a nonzero translation cannot preserve a bounded positive-volume set modulo null sets. For each fixed $jp>1$, the variance divided by $n$ tends by $L^2$ translation continuity to $\norm{\phi}_2^2\int C_X^j/j!$ for the unweighted term.

For joint Gaussian convergence first keep finitely many such orders and compactly supported bounded tests. Restrict all sizes to $r_i\le H$ in the \emph{compensated kernels}. The variance error divided by $n$ is at most
$\norm\phi_2^2\int (C_X^j-C_{X,\le H}^j)/j!$, tending to zero by domination, where the latter covariance restricts \eqref{covgr} to $r\le H$. For the retained kernels each connected moment diagram of $h\ge3$ rows has integral $O_H(n)$ with a constant depending also on the orders and $h$. In fact each kernel is bounded by $H|K|\norm\phi_\infty$, one center ranges over volume $O_H(n)$ and all other centers lie within bounded distances by connectedness. The size measure here is finite. Equivalently the retained integral at a site uses $P_j(X_{\le H},\mu_{\le H})/j!$ with the truncated mean $\mu_{\le H}=|K|\int_0^H r l(r)\dd r$. Truncating the count inside $G$ without changing the expansion could introduce lower orders. The partition argument of Lemma~\ref{lem:tuple} now gives vanishing normalized cumulants above two for any linear combination. The second cumulant is the sum over matching orders by \eqref{iso}. Passing to $H\to\infty$, then approximating tests in $L^2$ and using \eqref{graintail}, proves \eqref{grainshort} and the joint assertion for these orders.

\paragraph{Rare and critical intersections.}
It remains to study finitely many orders $jp\le1$. For the smallest size $r$ in a dyadic band $[B,2B]$ with $B$ sufficiently large, the corresponding integral $I$ satisfies
\begin{equation}\label{gbands}
 \E|I|\le C_j n\norm\phi_1 B^{-jp},\qquad
 \E I^2\le C_j n\norm\phi_1\norm\phi_\infty B^{1-jp}.
\end{equation}
For the first estimate integrate centers first in the kernel with $|\phi|$. The result is $n\norm\phi_1 |K|^j\prod r_i$. Each size above $B$ contributes $O(B^{-p})$ on integration. For the second estimate use also $|K_{n,j}|\le 2B|K|\norm\phi_\infty$ and \eqref{iso}. For all bounded smallest sizes together the variance is $O(n\norm\phi_1\norm\phi_\infty)$ by the same argument. Restricting to some ratio $w_i>L$ saves a factor $O_j(L^{-p})$ in both band bounds, since one size then exceeds $LB$. At bounded ratios, nonzero intersection forces bounded translations $z_i$ in \eqref{tuplecoords} by boundedness of $K$. Also
\begin{equation}\label{shape}
 \int A_j\prod_{i>1} dz_i=|K|^j\prod_{i>1}w_i,\qquad
 0\le A_j\le |K|
\end{equation}
by Fubini. This proves integrability of all shape powers at least one against $M_j$ and strict positivity of their integrals.

For $jp<1$ take $b_n=n^{1/\nu_j}$. The variance below $\epsilon b_n$ is $O(n+n(\epsilon b_n)^{1-jp})$ by summing orthogonal bands. Above $H b_n$ the first norm is $O(n(H b_n)^{-jp})$. Since $b_n^2=n b_n^{1-jp}$ and $b_n=n b_n^{-jp}$ these are the requisite small and large truncation bounds. On the middle band large ratios are negligible by \eqref{gbands}. When $jp=1$, truncate at $\sqrt n$ at first norm cost $O(\sqrt n)$, omit bounded minima in second norm and remove large ratios by summing variance bounds up to $\sqrt n$. Their normalized variance cost is $O(L^{-p})$.

For compactly supported continuous tests, on the retained ranges $a$ lies in a common bounded set and
\[
 \frac{K_{n,j}}r=\int_{K\cap\bigcap_{i>1}(z_i+w_i^{1/D}K)}
     \phi\big(a+(r/n)^{1/D}t\big)\dd t
 \ \longrightarrow\ \phi(a)A_j(\omega)
\]
uniformly as $r/n\to0$. Lemma~\ref{lem:tuple} now gives \eqref{grainstable} at that order or the critical Gaussian constant after removing the cutoffs. The limit at the lower end of the stable ray is taken in second mean, at the upper end in first mean, by \eqref{shape} and $\phi\in L^1\cap L^2$. This also constructs the limiting independently scattered integral, since disjoint spatial supports use disjoint portions of the limiting Poisson measure. For general tests approximate in $L^1$ with uniformly bounded sup norms by continuous compactly supported functions. Applied to differences, \eqref{gbands} below and above $b_n$ bounds the normalized small-size variance and large-size first moment by constants times the $L^1$ error, with the analogous split at $\sqrt n$ in the critical row. The limit exponents converge by $L^{\nu_j}$ or $L^2$ approximation. Nondegeneracy follows from \eqref{shape}, and for the summable orders from continuity and positivity of $C_X$ at zero by translation continuity.

Finally, different stable orders have disjoint retained size bands eventually since $1/\nu_j$ decreases strictly. They are also disjoint from the bounded-ratio critical band. Remove minima below any fixed $H$ from the latter and the stable bands to separate them from the bounded-size approximations of summable orders. This proves joint independence in the limit by successive truncation, including within the Gaussian family by zero cross-covariances. The first nonzero order dominates all higher orders when $qp\le1$ by the strict ordering of scales and \eqref{graintail}. In the last row the entire sum contributes. This proves Theorem~\ref{th:grain}. \hfill$\square$

\subsection{Variance and two checks of the constants}\label{sec:gvar}

For $qp=1$ the variance of $T_n(G,\phi)$ divided by $n\log n$ tends to $d_q^2\cK_q\norm\phi_2^2$. To see this use \eqref{grainchaos} and split the minimum at $n$. Above $n$ the variance at order $q$ is at most $C n^2\norm\phi_1^2 n^{-qp}$, by bounding the measure of grains covering two locations with sizes above $n$ by $C n^{-p}$. Below $n$ use the same shape cutoff and $r=n^\theta$ argument as in \eqref{critvar}, now on $0<\theta<1$. For compact continuous tests the normalized kernel is bounded with bounded spatial support, and converges at every $\theta<1$. Equation~\eqref{gbands} gives test approximation and the shape tail. Higher orders cost $O(n)$ by \eqref{graintail}.

For $qp<1$ the variance divided by $n^{2-qp}$ tends to
\begin{equation}\label{gvar}
 \frac{d_q^2}{q!}\iint\phi(a)\phi(b')\, C_*(a-b')^q\dd a\dd b',
 \quad C_*(h)=c_l\int_0^\infty
 |r^{1/D}K\cap(h+r^{1/D}K)|r^{-1-\alpha}\dd r\quad(h\ne0).
\end{equation}
Indeed $n^p C_X(n^{1/D}h)\to C_*(h)$ off zero by substituting size $nr$, with $r$ bounded below by a positive multiple of $|h|^D$. The normalized covariance series is dominated by $C |h|^{-Dqp}$ by \eqref{covbound}, integrable near zero against the test autocorrelation and bounded at infinity. Higher terms vanish there since $C_X(n^{1/D}h)\to0$ and the coefficient squares are summable with their Poisson weights. This proves \eqref{gvar}. Its positivity for a nonzero signed test follows also by Fubini. The integral without $d_q^2$ is the squared norm of the ordered intersection kernel with test $\phi$ and pure power size density $c_l r^{-1-\alpha}$. Absolute integrability follows from the same bound with $|\phi|$. On any bounded set of ratios with positive overlap mass, that kernel divided by the minimum size converges in $L^2$ of the first center to $A_q\phi$ as the minimum decreases to zero by translation continuity. Thus its norm is positive. In this row $2-qp>2/\nu_q$.

The stable exponent \eqref{grainstable} has positive and negative radial coefficients
\[
  \left(\int A_q^{\nu_q}\dd M_q\right)
     \int_{\R^D}(\pm d_q\phi(a))_+^{\nu_q}\dd a
\]
respectively, by radial substitution. For a canceled excursion contrast take $G(v)=\one_{\{v\ge2\}}-\mu\one_{\{v\ge1\}}$. The Poisson falling-factorial identity gives $d_j=\E[\Delta^j G(N)]$ with $\Delta G(v)=G(v+1)-G(v)$, directly by \eqref{charlier}. Thus $d_1=0$ and $d_2=e^{-\mu}$. The limit for a nonnegative nonzero test has positive jumps for $1<\alpha<3/2$ and is Gaussian in the other two rows.

For a check at every critical rank take $D=1$, $K=[0,1]$, $p=1/q$, $q\ge2$ and $l(r)=\alpha r^{-1-\alpha}\one_{\{r\ge1\}}$. To integrate the squared overlap choose two locations in the unit interval at separation $t$. Each further interval contributes
$\int_1^\infty(w-t)w^{-1-\alpha}\dd w=1/p-t/\alpha$.
Ordering these further sizes gives
\[
 \cK_q=\frac{2\alpha^q}{(q-1)!}\int_0^1
       (1-t)(1/p-t/\alpha)^{q-1}\dd t
       =\frac{2}{q!\,p^q}.
\]
Indeed the derivative of $t(1/p-t/\alpha)^q$ is $q$ times the integrand in $t$. Independently $C_X(h)=|h|^{-p}/p$ for $|h|\ge1$, so integrating $C_X^q/q!$ against $(n-|h|)_+$ gives the same full logarithmic constant. Scaling the interval shape by a factor $a>0$ multiplies $\cK_q$ by $a^{q+1}$ from the two volumes and the $q-1$ translations.

For an explicit critical check let $D=1$, $K=[-1,1]$, $l(r)=\tfrac32 r^{-5/2}\one_{\{r\ge1\}}$, $G=P_2/2!$ and $\phi=\one_{[0,1]}$. The overlap length is two for $|z|\le w-1$, then $w+1-|z|$ through $w+1$, then zero. Thus
\[
 \int A_2(w,z)^2\dd z=8w-8/3,\qquad
 \cK_2=\tfrac94\int_1^\infty(8w-8/3)w^{-5/2}\dd w=32.
\]
Independently \eqref{covgr} gives $C_X(h)=4\sqrt{2/|h|}$ for $|h|\ge2$ by integrating $(2r-|h|)_+$. Integrating $C_X(h)^2/2$ over both signs with weight $(n-|h|)_+$ gives $32n\log n+O(n)$. The weak variance on the logarithmic scale is $16$.

\section{Scope and open questions}

The zero set proved here is a set of fixed connection thresholds for each fixed heavy exponent. Its number of components, the location of a particular zero, and any derivative of the response at a zero remain open here. Neither the finite list of thresholds nor the observation protocols assert sample-path convergence in the threshold. The graph proof uses ordered one-dimensional neighborhoods and the first homology cone formula. The all-order assertion in Theorem~\ref{th:grain} uses the Charlier expansion of a single-site observable. It gives no corresponding all-order expansion for graph homology. Changing the window convention, letting the graph parameters vary with length or allowing the grain intensity to grow would require separate estimates.

\appendix
\section{A quantitative example at a fixed threshold}\label{sec:numeric}

Take $\beta=1$, $\gamma=3/4$. Two conclusions independent of the sign at this point are
\[
 \PP(B_n=0)\sim 6(2^{1/3}-1)2^{-4/3}n^{-1/3},\qquad
 \Var B_n\sim V n^{5/3}.
\]
In addition $\IQR(B_n)/n^{3/4}\to |c|w_*$, where $w_*$ is the interquartile width of $Z_{4/3}$. This follows by quantile convergence in \eqref{leading}, including convergence of both centered quartiles to zero if $c=0$. We give a deterministic calculation of $w_*$ and separately a statistical estimate of $c$.

\subsection{The width of the driver}

For $t>0$ the characteristic function in \eqref{driver} is
$\exp(-C e^{i\pi/3}t^{4/3})$, $C=3\Gamma(2/3)$. Indeed twice integrating the compensated Laplace exponent by parts gives $3\Gamma(2/3)s^{4/3}$ for $s>0$, then continue to $s=-it$ from the right by domination. The characteristic function decays faster than any exponential, so its density is analytic and the distribution function $F$ strictly increasing. Fourier inversion gives
\begin{equation}\label{width}
 F(-x)=\frac34-\frac{3}{4\pi}
 \sum_{k\ge1}\frac{\Gamma(3k/4)}{k!}(x C^{-3/4})^k\sin(\pi k/4),
 \qquad x\ge0 .
\end{equation}
For details, integrate the imaginary part of $e^{itx}\E e^{itZ_{4/3}}$ against $-dt/(\pi t)$ on the positive half-line and add $1/2$. This inversion follows by first inserting $e^{-\eta t}$, integrating the sine to an arctangent, and sending $\eta\downarrow0$. At zero, $v=t^{4/3}$ gives $1/2+(3/(4\pi))\arctan\sqrt3=3/4$. Expand $e^{itx}-1$ using absolute domination at infinity. The gamma integral contributes phase $-\pi k/4$ in addition to $i^k$, giving \eqref{width}.

Thus $w_*$ solves the sum in \eqref{width} equal to $2\pi/3$, and
\[
 3.89053209<w_*<3.89053210 .
\]
Here are finite arithmetic details for the bracket. For $\Gamma(a)$ with $a\in\{1/4,1/2,3/4,2/3,1\}$ take $D=81$ for denominator four and $64$ otherwise. Lower and upper bounds are the sums
$\sum_{i=0}^m(-D)^i D^a/(i!(i+a))$ with $m=341,340$, respectively, adding $(3/8)^D$ to the upper sum. Taylor remainders on $[0,D]$ and $e^{-D}<(3/8)^D$ prove these bounds. Use the gamma recurrence, and bracket $\pi$ by $16\arctan(1/5)-4\arctan(1/239)$ with 39 and 40 terms of the alternating series. For reproducibility, round the bounds for $C$, the first four gamma values $\Gamma(3j/4)$, $\sqrt{1/2}$ and $(x^4/C^3)^{1/4}$ outwards on the $10^{-15}$ grid, comparing powers for the roots. For each $j=1,\ldots,4$ step by four using multiplier $(3k/4)(3k/4+1)(3k/4+2)$ on the gamma value. Sum through $k=100$, bounding each residue tail by twice the first omitted absolute majorant with the sine replaced by one. The ratio of majorants four apart is at most $(xC^{-3/4})^4/(k+4)$, with $xC^{-3/4}<3/2$. These bounds enclose the sum minus $2\pi/3$ at the two endpoints respectively in $(-5.77,-5.75)10^{-9}$ and $(8.23,8.26)10^{-10}$.

\subsection{Birth weights and a probabilistic estimate of the sign}

Here we give the analytic bounds behind a numerical illustration. Keep $D_0'$ for the probability that the full-line older link of a vertex inserted at mark one has two components. Each side of the link is a clique. Indeed the distance between two vertices on the same side is at most the larger distance to the inserted point, and their mutual threshold dominates both thresholds to that point. This holds at every insertion age by scaling. Put $p_e=e^{-4}$ for the empty-link probability. Write $k$ for the number of components containing an edge in the bipartite graph of cross edges between the two sides, and $K_e=\E(k-1)_+$. Below, a disconnected link means that both sides are occupied and $k=0$.

In the finite age filtration a nonempty disconnected older link gives either a merger or one loop birth. In the latter case its two sides were already joined by an earlier path. An empty link starts a component. The number of loop deaths at the insertion is bounded by $(k-1)_+$. To see this, use the two side cliques to contract spanning trees in the cycle calculation. All internal cycles are boundaries. Cross edges sharing an endpoint agree modulo side paths and triangles. Thus at most $k$ edge generators remain between two contracted vertices, giving at most $(k-1)_+$ independent cycles in the link. The image term in \eqref{D} bounds deaths by this number.

Record a birth mark $b'$ for each homology generator. When a relation arises, eliminate the latest born available generator in the relation. In degree zero this keeps the oldest component. More explicitly, order current generators by birth and choose a basis of the kernel of the next map with distinct last nonzero coordinates by elimination from the right. Normalize each pivot to one and replace the corresponding generator by the relation itself. This triangular substitution preserves every span of an initial segment in birth order. The nonpivot images are independent and can be extended by new generators in the target. Inductively the image from each earlier time has dimension the number of generators born by then and still alive. Thus component classes dying at $a$ contribute $(b')^{\gamma-1}-a^{\gamma-1}$ to the distance integral divided by $\beta$, and loops surviving to one contribute $-(b')^{\gamma-1}$. Indeed the length on which $A(t)\ge b'$ is $\beta(b')^{\gamma-1}$. Applying this to the finite ranks, then using \eqref{tile} and the uniform expected bound $C A(t)$ per length from the cone charge, gives
\begin{equation}\label{birth}
 c/\beta=\lim_{n\to\infty}\frac1n\E\left[
 -\sum_{\rm disconnected}a^{\gamma-1}
 +\sum_{\rm mergers}(b')^{\gamma-1}
 +\sum_{\rm loop\ deaths}(b')^{\gamma-1}\right].
\end{equation}
Here the first sum uses insertion marks and the last two use the births of dying classes. This follows by subtracting all loop births and adding back the births of loops that die.

At a disconnected link rescale its insertion to mark one and explore the earlier graph. A path between sides certifies a loop birth. If one side's component is exhausted and its oldest mark is at least as large as the oldest discovered on the other side, a merger is certified with known ratio $T_*=(a/b')^{1-\gamma}$. If both are exhausted use the larger of their two oldest marks. Count mergers with $T_*>6$ as unresolved. Let $C_e$ be the probability of certified connection, $L_e$ the mean of $(T_*-1)$ times the certified merger indicator, and $U_e$ an upper bound on the unresolved disconnected probability, for any such finite certification procedure. Then
\begin{equation}\label{sandwich}
 C_e-L_e-p_e^{1-\gamma} U_e^\gamma
          -(D_0')^{1-\gamma} K_e^\gamma
 \ \le\ -\gamma c/\beta\ \le\ C_e-L_e+U_e .
\end{equation}

Indeed certified contributions in the negative of \eqref{birth} carry factor $a^{\gamma-1}$ and integrate to $1/\gamma$ times their rescaled scores. For fixed insertion age and interior relative location, the finite older link and all points used in a successful finite full-line exploration eventually lie in the interval. Exhaustion in the full graph remains valid in the restriction. Thus one may use these certificates there, counting boundary failures as unresolved, by dominated convergence. The link degree dominates the cross-component cost. Unresolved insertions add at most $U_e/\gamma$ to the upper bound before multiplication by $\gamma$. The lost component birth mass per length for unresolved mergers is at most $U_e$, and the available birth density per unit mark tends to $p_e$. For loop deaths these bounds are $K_e,D_0'$, the latter an upper bound from disconnected links. These assertions follow by inserting at each mark, using \eqref{older} and rescaling. For a measure of mass at most $r$ and density bounded by $f_0$, the integral of $s^{\gamma-1}$ is at most $f_0^{1-\gamma}r^\gamma/\gamma$ by filling the earliest marks first. The same bound holds in the limit for the selected expected birth measures. Indeed every weak subsequential limit is dominated by the limiting available measure by bounded convergence of the available densities, and the weight on $(0,\epsilon)$ costs at most $\epsilon^\gamma/\gamma$ since at most one birth of each type occurs per point. This proves \eqref{sandwich} without assuming that a component search always terminates.

\paragraph{Numerical evidence.}
In units of $\lambda=1/2$, with $q'=u^{1/4}$, intensity becomes $2(q')^3\dd x\dd q'$. The central neighborhood has $\Pois(4)$ count and independent points with $q'$ uniform on $(0,1)$ and $x=X/(q')^3$ for $X$ uniform on $[-1,1]$. For two points the test is
$|X_i(q'_j)^3-X_j(q'_i)^3|\le\max(q'_i,q'_j)^2$.
For exploration from a point of transformed mark $s$, older neighbors have $\Pois(4)$ count and uniform mark ratio $q'/s$. Younger candidates have mark intensity $4(q')^2/s^3$ on $(s,1]$. Generate them by a Poisson process of intensity four on unit strips in $(q',v)$ with $0<q'\le1$ and $0\le v\le\lceil s^{-3}\rceil$, retaining $q'>s$ and $vs^3<(q')^2$. In either case locate uniformly in the connection interval. Discard points in previously exposed neighborhoods, including the central one. This generates fresh Poisson restrictions by independent increments conditionally at each step. Test new points against the opposite list for a path. Expand the side with larger current minimum mark when both have unexplored vertices, in discovery order within a side. Stop unresolved if expansion would use $s<1/6$ or more than 100 expansions are needed.

The table gives two separate sampling summaries, each with $N_s=300\,000\,000$ centers. For each certified merger, round $4096(T_*-1)$ down and up using its enclosing interval to give lower and upper integer losses. Other trials have loss zero. The last row sums the squares of the upper integers.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Run 1 & Run 2\\
\midrule
Disconnected links & $980\,458$ & $981\,206$\\
Certified connections & $280\,596$ & $281\,772$\\
Certified mergers & $699\,702$ & $699\,278$\\
Unresolved disconnected links & $160$ & $156$\\
Ambiguous central trials & $0$ & $0$\\
Sum of $(k-1)_+$ & $756$ & $696$\\
Lower integer loss sum & $465\,721\,420$ & $464\,749\,253$\\
Upper integer loss sum & $466\,421\,122$ & $465\,448\,531$\\
Upper integer squared loss sum & $666\,249\,587\,346$ & $664\,535\,260\,543$\\
\bottomrule
\end{tabular}
\end{center}

The sampling used unit uniform cells of width $2^{-50}$ and their affine images for signed uniforms. For the cleared central edge comparison, classify differences of absolute value below $2^{-42}$ as ambiguous. This tolerance covers cell widths and binary64 rounding to nearest. Each of the three monomials uses at most four factors bounded by one, each input error is at most $2^{-49}$, and fewer than 16 rounded operations with intermediates of absolute value at most four suffice. A central cell touching the origin in position or zero in mark is also charged as ambiguous. Exploration uses outward interval bounds and stops unresolved on ambiguous path tests. For each $\Pois(4)$ draw compare a uniform 64-bit integer with the floors of $2^{64}$ times the successive $\Pois(4)$ probabilities of counts at most $j$, $0\le j\le28$. An equality or a count beyond the table is ambiguous. These floors can be computed by enclosing $e^4$ by its series through order 100 with the remaining tail bounded by the first omitted term divided by $1-4/102$.

The following calculation quantifies sampling uncertainty for these totals. Assume independent unbiased sampling, correct Poisson generation and valid outward arithmetic bounds on the classifications and losses. Use upper counts including any ambiguous centers for disconnection and unresolved events. For the cross cost use 13 on such centers and add $10^{-11}$ to its mean upper bound since, for $N\sim\Pois(4)$,
$\E[N\one_{\{N>28\}}]=4\PP(N\ge28)<10^{-11}$ by the Poisson series. For observations $0\le X\le b_0'$ of mean $m$, with $t=26/N_s$, each side of
\[
 |\bar X-m|\le\sqrt{2\E X^2\,t}+2b_0't/3
\]
fails with probability at most $e^{-26}$. Indeed the centered exponential series is bounded in log by $\theta^2\E X^2/[2(1-|\theta|b_0'/3)]$ for $|\theta|b_0'<3$, using $k!\ge2\cdot3^{k-2}$ for $k\ge2$. Applying the exponential bound to the sum with $|\theta|=x/(\E X^2+b_0'x/3)$ gives exponent at most $-N_s x^2/(2(\E X^2+b_0'x/3))$ for deviation $x$, which suffices.

Use $\E X^2\le b_0'm$ and solve the inequality for $m$ for the event counts, the truncated cross cost and the upper squared loss, with bounds $1,13,26$ respectively. Specifically, if the observed mean is $y$, put $a_0'=y+2b_0't/3$. An upper bound is $a_0'+b_0't+\sqrt{(b_0't)^2+2b_0'ta_0'}$ and a lower bound is $y-\sqrt{2b_0'yt}-2b_0't/3$. For losses use the respective rounded means and the resulting upper second moment with $b_0'=6$. For example in run 1 these give
\[
 \begin{aligned}
 .00092252&< C_e <.00094820,&\quad .00037337&< L_e <.00038521,\\
 D_0'&<.00329215,& U_e&<.00000101,\qquad K_e<.00000734 .
 \end{aligned}
\]
For the connection and merger-loss scores an uncertified case contributes zero. Disconnected, unresolved and cross-cost upper scores instead charge central ambiguities adversely. In particular a merger loss has upper rounded value at most $5+1/4096$, of square less than 26. The union bound uses at most nine one-sided allowances per run. Inserting the bounds before decimal rounding, using $p_e<.0184$ in \eqref{sandwich} and the deterministic width bracket, gives the following separate outward-rounded statistical intervals.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Run & $-c$ & $|c|w_*$\\
\midrule
1 & $[.000655775,.000767771]$ & $[.0025513,.0029871]$\\
2 & $[.000663501,.000774058]$ & $[.0025813,.0030115]$\\
\bottomrule
\end{tabular}
\end{center}
The nominal failure bound $9e^{-26}$ applies to each run separately under the stated sampling and arithmetic assumptions. The summaries allow recalculation of the bounds but do not reconstruct the random draws or exclude common implementation errors. These data favor a left power tail of index $4/3$. They give neither a deterministic sign nor a finite-window accuracy guarantee. No simulated result is used in the limit theorems.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}